\documentclass[11pt,a4paper]{article}
\usepackage[inner=29mm,outer=29mm,top=26mm,bottom=28mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Deciding Domination for Alternating Distance--Parity Tree Automata with Independent Counters},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Boundedness preorder and threshold languages on infinite binary trees}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{result}{Quantitative bound}
\newtheorem*{fact}{Lemma}
\theoremstyle{remark}
\newtheorem*{observation}{Remark}
\newtheorem*{example}{Example}
\theoremstyle{plain}
\newcommand{\N}{\mathbb{N}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\Even}{\operatorname{Even}}
\newcommand{\Plays}{\operatorname{Plays}}
\newcommand{\Fair}{\mathsf{Fair}}
\newcommand{\Cut}{\mathsf{Cut}}
\newcommand{\J}{\mathcal{J}}
\newcommand{\prodof}{\operatorname{prod}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\title{Deciding Domination for Alternating\\
Distance--Parity Tree Automata\\
with Independent Counters}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\makeatletter
\let\papertitle\@title
\def\@title{\parbox{.99\textwidth}{\centering\papertitle}}
\makeatother
\maketitle
\begin{abstract}
We decide domination for one-way alternating distance--parity automata on full infinite binary trees. Given their costs $f$ and $g$, the question is whether $f$ is bounded on $\{t:g(t)\le m\}$ for every natural number $m$. Both automata allow arbitrary parity and finitely many independent, unguarded counters that can increment, remain idle or reset.

By lowering the bound to be refuted for $f$, we can use a fixed number of copies per position even when histories reaching the same state at the same node require different replies. We retain distinct counter vectors for $g$ until we have eliminated the bound for $f$.

On explicit inputs, domination, uniform boundedness and stabilization of sublevels on regular languages take at most triply exponential time. Under domination we compute the least bound on $f$ for each $m$. For fixed automata $A,B$ with $a$ counters for $f$ and $k$ for $g$, the least bound is $O_{A,B}((m+1)^{ak})$ if $B$ is a nondeterministic B automaton. The degree is optimal for $a=1$ and $k\ge1$.

If one run must keep B reports at most $n$ and S reports above $n$, nondeterministic stabilization with one counter of each kind and only joint resets is $\Sigma^0_1$-complete under the promise that the family is increasing and $\Sigma^0_2$-complete without that promise.
\end{abstract}

\section{Introduction}

On the leftmost branch, a machine guesses whether a $b$ will ever appear. It can verify the absence of $b$ at cost zero. Alternatively it counts the $a$'s before the first $b$ and must eventually see that $b$. On the alphabet $\{a,b\}$ every tree has finite value, yet a tree whose leftmost branch begins with $a^j b$ costs exactly $j$. No single tree witnesses the failure of all bounds. The strategy may depend on the whole tree, while the bound must work across trees.

Call this cost $f$. A second machine makes the same guesses but counts only every second $a$. Its cost $g$ on $a^j b$ is $\lfloor j/2\rfloor$. Among trees with $g(t)\le m$, the largest value of $f$ is exactly $2m+1$. So $f$ is bounded on every set on which $g$ is bounded. We say that $g$ \emph{dominates} $f$.

Even at bound zero, choosing the input as the play unfolds can change the answer. A machine can guess the label of its left child and verify the guess there. Every fixed tree admits a correct guess. An adversary who sees the guess before labelling the child can always falsify it. The game must keep the label fixed across all these plays.

\subsection{Which sets of trees admit a common bound?}

For a finite alphabet $\Sigma$, let $T_\Sigma$ be the set of maps $\{0,1\}^*\to\Sigma$. A one-way alternating automaton plays on a fixed tree $t\in T_\Sigma$. At each node Runner offers a set of moves and Defender selects one of them. The move leads to a child, emits a priority and updates counters initially set to zero. We denote by $\Even(\pi)$ the condition that the largest priority recurring infinitely often on the play $\pi$ is even, and by $\cost(\pi)$ the supremum of all counter values along $\pi$. The value $f(t)$ is the least cap under which Runner can ensure even parity on every play without exceeding the cap. We set $f(t)=\infty$ if no such cap exists.

Our main result, Theorem~\ref{thm:compare}, decides whether $g$ dominates $f$ for two such automata with arbitrary parity and any finite numbers of independent counters. Neither automaton may test a counter in a transition. Either may count all values, count only reported values (checked B), or present the sublevels in dual S form. Under domination we can compute, for each $m$, the least $n$ bounding $f$ on $\{g\le m\}$. Otherwise we can find a single $m$ and, for each $n$, a regular tree $t$ with $g(t)\le m$ and $f(t)>n$. Testing both directions decides equivalence. This answers the cost-PATA question on slide~14 of L\"oding~\cite{Slides} for these presentations.

For $g=0$ every sublevel is the set of all trees. We develop the proof first in this case, known as \emph{uniform universality}~\cite{CL08}.

\begin{theorem}[Uniform boundedness]\label{thm:main}
For a one-way alternating parity tree automaton with independent, unguarded increment, idle and reset counters, it is decidable whether
\begin{equation}\label{eq:main}
 \exists n\in\N\quad\forall t\in T_\Sigma\quad\exists\sigma_t\quad
 \forall\pi\in\Plays(t,\sigma_t)\quad
 \Even(\pi)\ \land\ \cost(\pi)\le n .
\end{equation}
Here $\sigma_t$ is a strategy for Runner and $\N$ includes zero. One algorithm handles all finite numbers of counters, states and priorities and computes a witnessing $n$ whenever one exists. This includes nondeterministic automata, with $\sigma_t$ replaced by a run.
\end{theorem}

Let $D_n(t)$ denote the winning condition on the fixed tree $t$ at cap $n$, let $L_n=\{t:D_n(t)\}$ and let $D_n$ stand for $\forall t\,D_n(t)$. For each $n$ we can store the bounded counters in the state and send an overflow to a rejecting sink. Rabin's theorem~\cite{Rabin} then decides $L_n=T_\Sigma$. Trying these tests in succession has no stopping criterion on the first example, where every cap fails.

The quantifier over a common cap arises in the nondeterministic parity index problem. Colcombet and L\"oding~\cite[Theorem~2]{CL08} reduced it to uniform universality for distance--parity automata with nested distance colours. An increment clears all lower counters and a reset also clears its own counter. Each colour thus describes a vector of independent operations in our model, and a state colour can be emitted on both outgoing edges. In the transduction games of Idir and Lehtinen~\cite[Theorem~1 and Remark~12]{IL}, even after fixing a priority interval for a guidable automaton one must find a parameter that works on every input.

\subsection{Alternation and the two bounds}

In the boundedness preorder of regular cost functions~\cite{Col09,Col13}, domination takes the form
\begin{equation}\label{eq:preorder}
 f\preceq g
 \quad\Longleftrightarrow\quad
 \forall m\in\N\ \exists n\in\N\ \forall t\in T_\Sigma\
       \bigl(g(t)\le m\ \Longrightarrow\ f(t)\le n\bigr).
\end{equation}
Indeed, every set of bounded $g$-cost lies in one of the sublevels $\{g\le m\}$, and each sublevel is itself a set of bounded cost.

Alternation matters on both sides of~\eqref{eq:preorder}. Several moves can lead to the same child in the same state with different counter values. A choice that keeps one history within its budget may exhaust the budget of another. In particular, dualizing a nondeterministic B automaton exchanges the players and can leave several replies in the same direction. We cannot use duality to assume a nondeterministic S automaton on the left.

On finite trees Colcombet and L\"oding~\cite[Theorem~13]{CL10} decide comparison. For weak and quasi-weak cases on infinite trees see~\cite{BCKPV,KV,VB11}. Vanden Boom~\cite[Theorem~4.32]{VB12} compares nondeterministic S-parity on the left with nondeterministic B-parity on the right. Colcombet~\cite[Corollary~8.11]{HDR} treats the nondeterministic S-Muller/B-Muller case. Colcombet, Kuperberg, L\"oding and Vanden Boom~\cite[Theorem~7]{CKLV} allow counter-free parity or B-co-B\"uchi on the left and counter-free parity, B-B\"uchi or nondeterministic B-parity on the right. Even for $g=0$ this leaves the case of an alternating left automaton with counters and arbitrary parity.

Benedikt, ten Cate, Colcombet and Vanden Boom~\cite[Theorems~3 and~12]{BTCV} give an elementary time bound for nondeterministic S/B comparison and study a two-way distance model with one counter that never resets. Their arbitrary-priority bound for that model invokes an infinite-word duality result described there as unpublished. The boundedness and strong unboundedness conditions of Boja\'nczyk and Colcombet~\cite{BC} concern sequences of gaps on words. Here one bound must cover all branches of all trees in a sublevel.

For explicit one-way automata our decision procedures take at most triply exponential time. There is also a quantitative question for a \emph{fixed} pair of automata. How fast can the least sufficient $n$ grow with $m$? With $k_A$ counters on the left and $k_B$ on the right we obtain $2^{O((m+1)^{k_B})}$. A nondeterministic B automaton on the right gives $O((m+1)^{k_Ak_B})$, with optimal degree for $k_A=1$ and $k_B\ge1$. Exact numerical comparison is a different problem. The constant costs $1$ and $2$ dominate each other, and exact inequality is already undecidable on words~\cite[Theorem~1]{CD}.

\subsection{Stabilization and the role of the threshold}

In the opening example the two guesses are initial offers. The first rejects on $b$ and otherwise idles with even priority. The second increments with odd priority on $a$ until $b$ takes it to an accepting idle sink. All right subtrees go to the sink. Each larger cap admits more trees. At the opposite extreme, an odd idle loop gives a constant chain of empty languages, although uniform universality still fails.

The levels stabilize precisely when the cost is bounded on their union, the \emph{finite domain}. This union can be nonregular. We find its least regular superset by asking which regular trees belong to it. Theorem~\ref{thm:stabilize} decides stabilization on any given regular restriction for all-values B, checked B and dual S sublevels, and computes the least cutoff and a limit automaton on success. In the weighted limitedness result of Colcombet and L\"oding reported as announced in~\cite[Definition~7.1 and Theorems~7.2--7.3]{BOW}, one bound must cover the entire ordinary accepted language for a single accumulated nonnegative weight. A forced even loop of weight one fails that test on every tree, yet its finite levels are all empty.

What if \emph{one} strategy must keep B reports at most $n$ and S reports strictly above the very same $n$? For a nondeterministic automaton with one counter of each kind and only joint resets, stabilization is $\Sigma^0_2$-complete (Section~\ref{sec:mixed}). Under the promise that the languages increase it is $\Sigma^0_1$-complete. The proof of the latter upper bound separates the two thresholds and describes the feasible pairs in Presburger arithmetic.

\subsection{How can a finite game respect a fixed input?}

The guess about the left child illustrates the distinction between a choice on a known input and one made as letters arrive, familiar from history determinism~\cite{Col12}. We let the player supplying the tree commit to replies against \emph{all} possible choices at a node. The price of this commitment is memory.

On an arbitrary fixed tree, a \emph{refutation} specifies at each node and state several copies, each giving a reply to every possible offer by Runner and a target copy at the child. We prove that for computable $K$ and $H$,
\begin{equation}\label{eq:refute}
 \neg D_{H(n)}(t)\ \Longrightarrow\
 \text{Defender refutes cap $n$ on $t$ with at most $K$ copies per position.}
\end{equation}
The bound on the number of copies is uniform, though the replies may depend on the node, the tree and the cap. On finite trees Colcombet and L\"oding~\cite[Lemmas~7 and~10]{CLCSL} already pass from a refutation at $N^k-1$ to a positional one at $N-1$ in their cost game. Fijalkow, Horn, Kuperberg and Skrzypczak~\cite[Theorems~2, 5 and~6]{FHKS} study memory for the player \emph{seeking} boundedness, giving a counterexample on finite arenas and positive trade-offs on thin tree arenas and word arenas. Here the number of positions per node is bounded but the set of branches is unrestricted.

Our parity-index paper~\cite{PW} supplies the adjacent indices and ordinal regions used to start new simulations below old ones, as well as the unconditional word game. Here compulsory increments can interrupt an inner simulation, and lower resets may continue forever while we force progress at the largest even reset mark. Once~\eqref{eq:refute} holds, Builder announces a letter and a table of replies at each node. Inspector chooses a branch. A private word automaton looks for a successful path through the tables on the completed branch, concealing the guesses that would let Builder change the tree.

For domination we require such a path only if every trace on the right succeeds. We retain the distinct right counter vectors while eliminating the left cap. The path test becomes conditional, but Inspector can still ensure a fair continuation of \emph{every} public prefix. Any right overflow would persist on that continuation. Thus a winning Builder must respect the right cap even on unfair plays. This finite-prefix argument lets us replace the right vectors by a finite monitor. One last difficulty concerns the order of moves. Builder must route an occurrence before seeing Inspector's choices about the current block of letters. We delay the monitor update by one round, until those choices are known to both players.

\section{Ordering the counters}\label{sec:normal}

Independent counters give us no outermost counter on which to induct. Ordering their names by the time of their last reset supplies one, at the cost of clearing some values early. We first ask how much of an original count can be lost in this way.

\subsection{Conventions}

An automaton has a finite set $Q$ of states and an initial state $q_0$. For each state and input letter the transition is a finite positive Boolean formula with atoms
\[
 (a,q',p,\mathbf u)\in
 \{0,1\}\times Q\times\{0,\ldots,d\}\times\{i,\mathrm{id},r\}^k .
\]
The atom moves to child $a$ in state $q'$, emitting $p$. Each coordinate of $\mathbf u$ acts on its own count $z$ by $i(z)=z+1$, $\mathrm{id}(z)=z$ or $r(z)=0$. The value after the move is visible to the cost condition. No operation can read another count.

In disjunctive normal form a disjunct is an \emph{offer}, and a named occurrence in it a \emph{reply}. Occurrences retain their names even when their directions agree. An offer records a local strategy for Runner in the formula. At a disjunction the strategy keeps one branch, whereas at a conjunction either branch is available to Defender. Induction on the formula identifies the possible leaves of such a strategy with the occurrences of an offer. Conversely each offer specifies a plan, up to arbitrary choices at unreachable disjunctions.

The plan can reveal choices on branches that Defender never takes. In $(a\lor b)\land c$, for instance, the offer specifies $a$ or $b$ even when the reply is $c$. For a fixed Runner strategy those choices can be recovered from the earlier history. Since the selected occurrence determines the path through the formula, induction over rounds preserves the possible sequences of occurrences under corresponding strategies, and hence all reports, recurring priorities and winning assertions.

A player with no move loses. Accepting and rejecting idle sinks replace truth and falsity, respectively, making the choices total. If $\Sigma$ is empty, all languages are empty, domination holds and all least bounds and cutoffs are zero. Henceforth $\Sigma$ is nonempty. Subtraction from a sufficiently large even number reverses a minimum-priority convention. The supremum for zero counters is zero.

At cap $b$, a play is legal until some value exceeds $b$, at which point Runner loses. Availability of a syntactic move never depends on a counter. The capped game is a parity game with finite branching, possibly on an infinite arena, by keeping the bounded vector and using an overflow sink. Appendix~\ref{app:games} gives positional determinacy for this product. A strategy can use the entire history. For a nondeterministic automaton an offer has one reply in each direction. From the root, induction on depth gives a unique history at each node under a fixed Runner strategy. This unfolds into a run and the converse follows by using its transitions. In the alternating case the unfolding is on histories, so several obligations at the same node may coexist.

To see the importance of a tree-wide bound, put $a$'s on a left spine. At the $j$th node, starting at $j=1$, put $j$ levels of $b$'s in the right subtree for odd $j$ and $j$ levels of $c$'s for even $j$, followed by $a$'s. The respective actions on $a,b,c$ are $(r,r),(i,r),(r,i)$ on both children, where $r$ resets and $i$ increments. All priorities are even. Although each branch sees at most one finite burst, the burst lengths have infinite supremum on this single tree.

\begin{observation}[Exact numerical comparison]
Exact numerical inequality and equality are undecidable already for finite-word distance automata by Krob's result as stated in~\cite[Theorem~1]{CD}. On trees the reduction encodes a finite word followed by a delimiter on the leftmost branch. Equal-length blocks allow unit increments and idles to realize every finite transition weight, with separate blocks for initial and final weights. The automaton guesses the transition at the start of the block, verifies the code in finite control and requires an accepting end at the delimiter. Waiting has odd priority, and all other branches and the tail after acceptance continue idly with even priority. Both machines assign infinity to invalid encodings, including missing delimiters, and their exact minimum weights to valid ones.
\end{observation}

\subsection{Serial actions and optional increments}

The first task is to order the counters without losing control of their original values. We subdivide each input edge by $k$ unary nodes, one per counter. The parent offer and reply emit the priority and leave the counters idle. Control records the destination and operation vector. The chain executes the coordinates in a fixed order by forced moves of priority zero, reading no further input. Distinct coordinates commute, and each value along the chain is either its old or its new value. Thus both cost and parity are unchanged.

The $k$ numerical levels carry the original counter names in order of last reset, oldest first, with a fixed initial order and level 1 outermost. This is the serial form of the permutation construction of~\cite[Lemma~5]{CL10}, also discussed for infinite words in~\cite[Lemmas~2.17 and~3.6]{VB12}.
\begin{itemize}
\item An increment of the name at level $i$ prescribes $I_i$, which increases level $i$ by one and clears all levels $j>i$.
\item A reset of this name prescribes $R_i$, which clears levels $j\ge i$ and moves the name to the end of the order, preserving the relative order of the others.
\item An idle move prescribes $E$, assigned index $k+1$. It changes nothing.
\end{itemize}
Only $R_i$ changes the permutation. A level whose name changes is cleared.

The induction will need a way of starting the inner levels afresh in exchange for one unit at an outer level. We therefore allow optional increments, called \emph{ticks}, on every move, including the idle choice step and the forced steps. Before an operation of index $i$, Runner may perform one $I_j$ at each member of an arbitrary subset of $\{1,\ldots,i-1\}$, in increasing order. The chosen subset is visible in the offer but leaves the available replies, priorities, permutation and ordinary destination unchanged. The cost includes all intermediate values, so even a tick immediately followed by a reset must fit the budget.

\begin{lemma}[Projection]\label{lem:projection}
Let $P_b(t)$ be Runner's winning assertion in this enlarged game. With $g_k(b)=(b+1)^k-1$ we have
\[
 D_b(t)\ \Longrightarrow\ P_b(t)\ \Longrightarrow\ D_{g_k(b)}(t).
\]
\end{lemma}
\begin{proof}
Runner can simply omit all ticks. Each level then stays below or equal to the original count of its current name, since increments preserve this inequality and resets clear every affected level. Thus $D_b(t)$ implies $P_b(t)$.

In the other direction we must account for increments erased by a clearing of the suffix. Consider a name over a finite interval since its last reset, or since the start if it has never reset. Its index can only decrease, when an older name resets. These index changes contribute no original increment of the chosen name, and each index $i$ occurs in at most one of the intervening stretches.

During a stretch at $i$ no prescribed $R_j$ with $j\le i$ occurs. The prefix of the first $i$ values increases lexicographically whenever the name increments, even if ticks first clear a suffix. More precisely, let $a_j$ count all operations $I_j$, compulsory or optional, in the stretch, for $j\le i$. Level $j$ can be cleared only by $I_h$ with $h<j$. Even with nonzero initial values,
\[
 a_j\le b\Bigl(1+\sum_{h<j}a_h\Bigr)\le b(b+1)^{j-1},
\]
where the second inequality follows by induction. Every increment of the chosen name on this stretch contributes to $a_i$. Summing $b(b+1)^{i-1}$ over $1\le i\le k$ proves the bound, including on unfinished intervals. For $k=0$ there is nothing to check.

Runner projects a winning strategy by simulating its tick choices and the forced chains privately, using the actual replies of Defender. Every resulting history lifts to a history of the enlarged game with the same original priorities. The estimate applies uniformly to all such histories.
\end{proof}

\begin{example}[Sharpness of the projection estimate]
The zero bound is attained by idling. For $b>0$ suppose the chosen name starts at level $k\ge1$. With the name at level $i$ and the first $i$ levels zero, counting up to $(b,\ldots,b)$ in base $b+1$ increments the rightmost level still below $b$ and clears its suffix. Level $i$ receives $b(b+1)^{i-1}$ increments. For $i>1$, a reset $R_1$ then moves the name to $i-1$ and clears all levels, so the construction continues down to level~1. Each prescribed action uses one original coordinate with all others idle. The chosen name never resets and accumulates exactly $g_k(b)$ increments. This shows sharpness for individual action sequences.
\end{example}

\section{Simultaneous replies on a fixed tree}\label{sec:width}

We adapt the adjacent-index construction of~\cite[Section~4]{PW} to simultaneous refutations on arbitrary input trees. Consider a finitely branching rooted tree with at most $W\ge1$ ordinary positions $x=(v,q)$ at each node $v$. Every continuing reply leads to a position at a child. An underlying offer prescribes a single hierarchical operation on $h$ levels with all its admissible tick subsets. The operations are performed before the reply. Priorities and destinations may depend on the reply, and are independent of the ticks. All offer and reply sets are finite. We also allow \emph{bare} terminal offers with no operation or ticks. A reply may end the game with either specified winner. Replace an empty reply set by a terminal reply winning for Runner. If no offer remains, give Runner a dummy bare offer losing to Defender. Overflow is checked before a reply takes effect.

In proof subgames we can test an ordinary destination by changing a failed test to a terminal loss for Defender. We can also stop on success, retaining the identity and intended destination of the reply for later use. Pre-existing terminals always take precedence. Such tests are fixed on the ordinary arena and independent of numerical values and tick subsets.

One copy is insufficient even in a small example with the original operations. At the root two offers send $(1,0)$ or $(0,1)$ to the same state at the left child, and accept immediately on the right. At the common state the only offer increments the first coordinate on the left and the second on the right, followed by accepting idle sinks. At cap 1 Defender must choose left after the first history and right after the second. A single reply there misses one history. Two copies work, although at cap 2 no refutation is possible.

A \emph{response graph} formalizes this use of copies. It has at most $K$ copies of each ordinary position. Each copy gives, for every named offer, one reply and, on continuation, a target copy. Designated copies serve as entries at specified positions. From each such entry, starting with zero counters, every legal play following the tables must lose for Runner, unless an explicit exit contract is in force. The tables cannot read the numerical vector. Since overflow ends play before the reply takes effect, an overflowing offer imposes no constraint on that reply. Unused cells admit arbitrary legal entries.

\begin{theorem}[Simultaneous response]\label{thm:width}
There are computable $K_h(W,d)$ and $F_h(W,d,n)\ge n$ with the following property. For $N\ge F_h(W,d,n)$, a single response graph of width $K_h(W,d)$ refutes cap $n$ from every ordinary position at which Defender wins at cap $N$ with zero counters. Entries may be requested at arbitrary depths, including below other entries.
\end{theorem}

\subsection{Simulations and reset marks}

A single table must serve histories arriving with different counts. The reason we can reuse an entry is monotonicity. All counts at cap $N$, including unspecified inner counts, lie in $\{0,\ldots,N\}$. Each elementary update is componentwise monotone, so a sequence legal from a larger vector is legal from a smaller one. At a transfer to a fresh entry we restart the \emph{simulation} at zero and leave the real vector untouched. This consumes no move. Until the next transfer, the same named moves keep the simulated vector below the real one. Histories sharing a copy follow the same table but each extends its own simulation. On an infinite play we must show either that transfers stop or that their recurrence settles parity.

For $h>0$, augment the ordinary position by a register for the maximum priority since the last prescribed $R_1$, initially zero. Include the current priority in the maximum. At $R_1$ output this maximum as the \emph{mark} of the reset and clear the register. Otherwise keep the updated maximum. With infinitely many such resets the largest recurring mark equals the largest recurring priority. The successive finite intervals exhaust the play, only finitely many contain any larger transient priority and infinitely many contain the recurring maximum. With finitely many resets the original parity test governs the tail. A transfer keeps all the ordinary data, including the current register. Only the simulated numerical vector starts over.

For example, a repeated three-step sequence of vectors $(i,r),(i,i),(r,i)$ has cost two. With priorities $3,p,1$ it accepts for $p=4$ and rejects for $p=5$. The priorities printed at reset steps alone do not distinguish these plays. After serialization the interval maximum still records the intervening peak.

The register raises the width to at most $V=(d+1)W$. Our induction parameter is the pair $(h,s)$ in lexicographic order, where $s$ counts the allowed marks on \emph{nonterminal} outer resets. Marks are ordinary reply data, independent of the ticks. We need only that the recurring maxima agree on paths with infinitely many outer resets, a property preserved when continuations are deleted. Removing marks leaves the register intact. Dropping a level invokes the theorem for $h-1$ levels with the existing ordinary data and, if necessary, a register for the new outer level. At $h=0$ a simultaneous positional parity strategy suffices by Appendix~\ref{app:games}.

The step in the outer count that makes this induction possible would fail without ticks. At cap~1 a forced $I_2$ followed by an even idle sink would let Defender win from $(0,1)$ by overflow but lose from $(1,0)$. A tick at level~1 lets Runner pay for a fresh suffix.

\begin{lemma}[One-unit shift]\label{lem:shift}
If Defender wins at cap $N$ from outer count $a<N$ and arbitrary inner counts, Defender wins at the same position from outer count $a+1$ and fresh inner counts. The simulation preserves extensions and all occurrences of each reset mark.
\end{lemma}
\begin{proof}
Only the first offer needs attention. Once the old strategy faces counts no larger than those in the new play, monotonicity allows the two plays to proceed in parallel. For a legal first offer with an inner operation or $E$, we insert a level-1 tick before the other ticks in the old play, coalescing it with an existing level-1 tick if present. This is legal since $a<N$. Both inner vectors are now zero before the remaining operations, and the old outer count is at most the new one. A compulsory $I_1$ already clears the inner levels, and $R_1$ clears everything. Neither needs a preliminary tick, and bare terminal offers are unchanged.

The same reply is available with the same ordinary effect and mark, even when terminal. Thereafter identical offers are legal in the simulation at every prefix, with the same priorities.
\end{proof}

Which coordinate of the induction can decrease? If no outer reset continues the play, a compulsory increment supplies an exit to the next index, and we can discard the outer level. Otherwise we remove the largest reset mark. Repeated restarts at that mark are harmless when it is odd. When it is even we shall have to rule out infinitely many such restarts (Section~\ref{sec:even}).

\subsection{Removing an outer level without continuing resets}\label{sec:adjacent}

Suppose $s=0$. For $0\le i\le n$ let $U_i$ consist of positions where Defender wins at $N$ with outer count $i$ and fresh inner counts. These sets increase because raising the count restricts legal plays. With $U_{n+1}$ equal to the whole arena, Lemma~\ref{lem:shift} puts every winning residual at count $i\le n$ with arbitrary inner counts in $U_{i+1}$, using the sentinel when $i=n$.

At index $i\le n$ we play on levels $2,\ldots,h$, renumbered from~1. The following two rules express what the discarded outer count can still guarantee.
\begin{enumerate}
\item Inner and idle offers retain all inner tick choices and omit the outer tick. A continuing reply must reach $U_{i+1}$ or Defender loses.
\item For $i<n$, $I_1$ becomes a bare exit offer with the same replies. A formerly continuing reply succeeds for Defender exactly when its destination belongs to $U_{i+1}$. At $i=n$ the offer disappears. Every $R_1$ has only terminal replies and becomes a bare offer preserving them. All other bare offers remain available.
\end{enumerate}
Defender wins this game from $U_i$ at cap $N$ by following the old strategy at outer count $i$ without voluntary outer ticks. Each ordinary residual passes the first test by the shift or the sentinel. For $i<n$ a compulsory increment is legal since $i<n\le N$ and clears all inner levels, so its residual passes the exit test directly. Since infinite continuations retain their priorities, the level induction gives a graph $G_i$ at cap $n$ from all of $U_i$ whenever $N\ge F_{h-1}(V,d,n)$.

Keeping all the $G_i$ at each position would make the width depend on $n$. The first index at which a fresh entry is available at $x$ is
\[
 m(x)=\min\{i:x\in U_i\},
\]
with the sentinel $m(x)=n+1$ when no index $i\le n$ qualifies. An incoming copy of $G_i$ satisfies $i\le a\le n$ and $m(x)\le i+1$, where $a$ is the real outer count. Requested starts have $i=a=0$. Whenever $i>m(x)$ we can replace the copy by the fresh entry of $G_{m(x)}$. If $i\le m(x)$ we retain the incoming copy, so in both cases the surviving index satisfies
\begin{equation}\label{eq:adj}
 l=\min\{i,m(x)\}\in\{m(x)-1,m(x)\}\cap[0,n],\qquad l\le a .
\end{equation}
Thus two groups suffice at $x$. What permits the replacement at the next step depends on \emph{where} we obtain a fresh entry. A voluntary tick pays for one at the source, whereas a compulsory increment guarantees one only at the destination.
\begin{description}[style=nextline]
\item[No outer increment.] The current copy of $G_l$ gives $m(y)\le l+1$ and index $l$ at the child $y$. An outer reset can only terminate here.
\item[Optional outer tick.] Legality gives $m(x)\le l+1\le a+1\le n$. The fresh entry of $G_{l+1}$ at \emph{the present position} can answer the remaining inner move because the real tick has cleared the inner counts. The continuation gives $m(y)\le l+2$ with index $l+1$. Since the current cell records the resulting reply and routed child directly, there is no need to store a third group.
\item[Compulsory increment.] Legality implies $l<n$. The exit reply comes from the \emph{current copy} of $G_l$. If originally continuing, it reaches $y\in U_{l+1}$ with the inner counts cleared, so we enter $G_{l+1}$ fresh at $y$. A restart at $x$ in $G_l$ could fail here, since $l=m(x)-1$ is possible.
\end{description}
In each continuing case the inequalities needed for~\eqref{eq:adj} hold at the target. The real count $a$ serves only to justify the rules. For instance, if $m(x)=n+1$ at a reached copy, then $l=a=n$ and no outer increment is legal. Each inner history is simulated since its last fresh start. On an infinite legal play there are at most $n$ outer increments, after which every change of index strictly decreases it. Hence a suffix stays in one graph and loses for Runner.

\subsection{An odd largest mark}

Suppose $s>0$ and the greatest allowed mark $e$ is odd. If $U$ is Defender's fresh winning region at $N$, each continuing outer reset marked $e$ can be treated as an exit testing membership of its destination in $U$. A winning strategy from $U$ passes the test because the actual reset clears all levels. Induction with one fewer mark supplies a graph whose successful exits we route to its own fresh entries. Infinitely many such exits give largest recurring mark $e$ and hence odd parity. Otherwise the last simulation wins, even if lower marks recur throughout it.

\section{An even largest reset mark}\label{sec:even}

We apply the ordinal regions of~\cite[Section~5]{PW} inside the induction on continuing reset marks. Suppose their maximum $e$ is even. A nonterminal $R_1$ marked $e$ is \emph{distinguished}. All other continuing outer resets are \emph{lower resets}. Restarting the same simulation at each distinguished reset could join finite pieces into a play on which $e$ recurs forever. Yet forbidding all infinite sequences of outer resets would exclude legitimate refutations. For instance, the intervals
\[
 (1,4,1),\quad(3,1),\quad(3,1),\quad\ldots
\]
can all close at priority~1. Since their marks are $4,3,3,\ldots$, Runner loses despite the infinitely many resets. We shall require strict progress only at distinguished resets.

\subsection{Heights and segments}\label{sec:segments}

A finite budget of distinguished resets need not exist on the given tree. Let Runner wait on an odd spine and, at depth $j$, optionally enter a side branch with exactly $j$ forced outer resets marked 2 followed by an odd idle tail. Waiting forever also loses. There are no compulsory increments. Defender wins, yet legal plays with no ticks can use arbitrarily many distinguished resets. On a finite presentation a positional winning policy in the capped product would exclude a reachable cycle through such a reset, and hence bound their number. On an arbitrary tree we use well-foundedness instead.

The ordinals in the next argument serve to choose the tables. No player will have to store them. Fix a winning Defender strategy $\tau$ from the given configuration at cap $N$. Work in the tree of its finite legal histories. For a history $u$ ending at an ordinary position, let $S(u)$ consist of the extensions in this tree ending immediately after the first distinguished reset following $u$. An infinite chain would have a union following $\tau$ with recurring maximum mark $e$, contradicting victory. The next-reset relation is therefore well founded and gives the height
\[
 d_\tau(u)=\sup\{d_\tau(v)+1:v\in S(u)\},\qquad \sup\varnothing=0 .
\]
If $v$ extends $u$ in this tree to an ordinary position without a distinguished reset, then $S(v)\subseteq S(u)$ and $d_\tau(v)\le d_\tau(u)$. For $v\in S(u)$ the defining supremum gives the strict inequality $d_\tau(v)<d_\tau(u)$.

The rank of a configuration is the least initial height of a winning strategy, with $\infty$ above the ordinals when no strategy wins. The minimum exists since the strategies form a set. Denote the rank at $x$ with outer count $a$ and fresh inner levels by $r(x,a)$. It is nonincreasing in $a$, since increasing the count restricts legal histories. Moreover, if a winning residual strategy at $x$ with outer count $u<N$ and arbitrary inner counts has height $\gamma$, then
\begin{equation}\label{eq:shift}
 r(x,u+1)\le\gamma .
\end{equation}
Indeed, the simulation of Lemma~\ref{lem:shift} maps the finite legal histories of the new strategy into those of the old one. It preserves extensions and reset marks, so each next distinguished reset maps to a next distinguished reset. Induction on the image height bounds the new height by the old one. Injectivity is unnecessary.

Let $K'$ be the width given by induction with one fewer mark on this augmented arena and $b\ge n$ its required cap. With $c=b+1$ we work at $N\ge 3Vc$. A segment of the smaller graph may have to hand a play to another component between resets. The extra unit in $c$ lets us bound the rank at just such a handover.

\newpage
\begin{samepage}
\begin{lemma}[Segment]\label{lem:segment}
Fix $a\ge0$ with $a+c\le N$, an ordinal $\theta$ and a comparison $\prec$ equal to $<$ or $\le$. There is a graph of width at most $K'$ at cap $n$ with fresh entries wherever $r(x,a)\prec\theta$. On each legal nonterminal arrival at $y$ it gives the following guarantees.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Arrival & Guarantee & Action\\
\midrule
No outer reset & $r(y,a+c)\prec\theta$ & Continue\\
Lower reset & $r(y,0)\prec\theta$ & Continue\\
Distinguished reset & $r(y,0)<\theta$ & Exit\\
\bottomrule
\end{tabular}
\end{center}
Original terminal outcomes and infinite plays without an exit favour Defender.
\end{lemma}
\end{samepage}
\begin{proof}
Stopping at a distinguished reset removes one continuing mark, so the induction applies if we can certify the rank at each exit. We turn failure of any displayed test into a terminal loss for Defender. A successful distinguished reset ends the game in Defender's favour, while all other successful tests allow play to continue.

To verify the tests at cap $b$ from zero we simulate a minimum-height strategy $\tau$ from outer count $a$ and fresh inner levels at cap $N$. Until the first outer reset the simulated outer count exceeds the actual one by $a$, and thereafter they agree. The respective upper bounds $a+b$ and $b$, together with equality of the inner vectors, ensure legality even during a list of ticks. At an arrival without outer reset the simulated outer count $u$ satisfies $u+1\le a+c\le N$. Hence~\eqref{eq:shift} gives
\[
 r(y,a+c)\le r(y,u+1)\le d_\tau(\text{current history})
 \le r(x,a)\prec\theta .
\]
Both kinds of reset leave a fresh vector. At a lower reset the height cannot increase and at a distinguished one it strictly decreases, as required in the last two rows. An infinite continuation still follows $\tau$, even if it contains infinitely many lower resets.

By the smaller-mark assertion there is now a graph at cap $n$ for all the requested entries. It may depart from $\tau$, but every legal history must still pass the tests since any failure would lose the game. The offset $a$ selected the game and adds nothing to the actual counters.
\end{proof}

\subsection{Requests that start at different depths}

A segment from Section~\ref{sec:segments} bounds the rank of each history that enters it. A new history starting farther down the tree has no reason to inherit the same bound. We shall therefore keep apart the histories present when a region begins and those that enter later. The former must make progress together. We give later starts a separate segment. While the region continues, the positions where even this second segment cannot start form a smaller domain, amenable to induction on the width.

A \emph{domain} $D$ assigns to each node $v$ a set $D(v)$ of at most $w\le V$ ordinary positions. The offset allowed on leaving such a domain is $L_w=3wc$.

\begin{fact}[Simultaneous entries in a domain]
For every such $D$ and ordinal $\alpha$ there is a graph $E(w,D,\alpha)$ at cap $n$ with the following properties.
\begin{enumerate}
\item It supplies simultaneous fresh entries at all $x\in D$ with $r(x,0)<\alpha$.
\item Every nonterminal arrival $y$ without outer reset has $r(y,L_w)<\alpha$. Every outer reset arrival has $r(y,0)<\alpha$. Both assertions include the first edge out of $D$, at which the graph returns control.
\item Original terminals and infinite plays remaining inside the domain favour Defender.
\end{enumerate}
\end{fact}
\begin{proof}
We prove the three assertions by induction on $w$, together with a width bound of $2wK'$ copies per position. In particular, a smaller graph occupies copies only inside its own domain. Its first edge out carries a guarantee and returns control before any copy at the destination is allocated. This convention lets us truncate a domain at a region boundary by taking it empty beyond the boundary.

All ranks refer to the unmodified cap-$N$ game, including at positions outside $D$. Domains will depend on the ranks at a node, independently of the first history to reach it. A transfer between components always starts a fresh simulation as in Section~\ref{sec:width}.

There are no entries for $w=0$. For $w>0$ we need three more applications of the ordinary-arrival estimate of Lemma~\ref{lem:segment} beyond the offset for a smaller domain. Their offsets are
\begin{equation}\label{eq:offsets}
 B=L_{w-1},\qquad H=B+c,\qquad U=H+c,\qquad L_w=U+c .
\end{equation}
At a given position we abbreviate $r(x,i)$ to $r_i$, so $r_0\ge r_B\ge r_H\ge r_U\ge r_{L_w}$. In~\eqref{eq:offsets} the gap from $B$ to $H$ covers an ordinary arrival of a history present at activation. The gap from $H$ to $U$ covers one of a later start. The last gap, from $U$ to $L_w$, lets an unfinished history continue while it waits for another activation.

We partition the nodes before routing any plays. At the root we apply the waiting rule before assigning a component to any request. A region may therefore begin at the root itself. Each other node inherits its parent's phase and updates it using the positions at that node.
\begin{itemize}
\item While waiting, the set of eligible positions is $G=\{x\in D(v):r_B<\alpha\}$. Waiting continues when $|G|<w$. Otherwise all $w$ positions qualify and a region begins with
\[
 \beta=\max_{x\in D(v)} r(x,B)<\alpha .
\]
\item In an active region with parameter $\beta$, two sets govern the next change,
\[
 Y=\{x\in D(v):r_B<\beta\},\qquad
 Z=\{x\in D(v):r_H>\beta\}.
\]
When $|Y|=w$, a new region begins at the maximum at $B$, strictly decreasing $\beta$. When $|Z|=w$, the region ends and the waiting rule applies at this same node, possibly activating another region immediately. In all other cases the old $\beta$ persists.
\end{itemize}
The sets $Y,Z$ are disjoint because $r_B\ge r_H$. At an activation the maximum at $B$ is attained and every $r_H\le\beta$, so no further phase change is needed there. Throughout a continuing active region $Y$ and $Z$ each have width at most $w-1$. The unique ancestral path determines the phase for all histories at a node. Children of the same node may have different phases.

While waiting, all fresh requests belong to $G$ since $r_B\le r_0$, so the smaller graph $E(w-1,G,\alpha)$ handles them. Its ordinary arrivals have $r_B<\alpha$ and its reset arrivals have $r_0<\alpha$. Both therefore stay in $G$ while waiting continues inside $D$. An unfinished history arriving at the boundary may have only $r_U<\alpha$. A separate segment at offset $U$ with comparison $<\alpha$ takes these histories. Its ordinary continuations satisfy $r_{L_w}<\alpha$, and either kind of outer reset gives $r_0<\alpha$, allowing a transfer to the smaller graph. Within this waiting region no transfer goes back.

In an active region we want two properties. A history present at activation must never reach a boundary where $Z$ fills the domain, and transfers within the region must be acyclic. For the first property we give the histories present at activation their own segment $P$ at offset $B$. Later starts use a second segment $S$ at offset $H$ or a smaller domain. Both segments use comparison $\le\beta$. The smaller graphs are
\[
 E_Y=E(w-1,Y,\beta),\qquad E_Z=E(w-1,Z,\alpha).
\]
At activation the maximum at $B$ allows every arrival and fresh request in $D$ to enter $P$ afresh. Later requests with $r_0<\alpha$ enter $E_Z$ inside $Z$ and $S$ outside $Z$, where $r_H\le\beta$. In particular, later starts never replenish $P$.

The three middle columns govern edges within $D$ in a continuing active region. Inequalities concern the destination. The instruction \emph{stay} keeps the component's chosen successor copy, and an arrow starts a fresh simulation. The last column records which arrivals the inequalities allow at a boundary with $|Z|=w$, using the old $\beta$ before any change of region.
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Source & No outer reset & Lower reset & Distinguished reset & At full $Z$\\
\midrule
$P$ & $r_H\le\beta$, stay & $r_0\le\beta$, stay & $r_0<\beta$, $\to E_Y$ & None\\
$S$ & $r_U\le\beta$, stay & $r_0\le\beta$, stay & $r_0<\beta$, $\to E_Y$ & Ordinary only\\
$E_Y$ & $r_B<\beta$, stay & $r_0<\beta$, stay & $r_0<\beta$, stay & None\\
$E_Z$ & $r_B<\alpha$, test $Z$ & $r_0<\alpha$, test $Z$ & $r_0<\alpha$, test $Z$ & All three\\
\bottomrule
\end{tabular}
\end{center}
The $Z$ test keeps the continuing copy in $Z$ and transfers to $S$ elsewhere, since then $r_H\le\beta$. An ordinary arrival from $S$ may itself lie in $Z$ and still continues in $S$. Arrivals from $E_Y$ stay in $Y$ by their guarantees. A distinguished exit from $P$ or $S$ has $r_B\le r_0<\beta$ and thus qualifies for $E_Y$. For $\beta=0$ such an exit is impossible.

After a lower reset the instruction to stay in $P$ or $S$ matters for parity. With greatest allowed mark~4, for instance, a segment might answer a repeated reset first with mark~2 and thereafter always with mark~1. Restarting it at every lower reset would make~2 recur forever. Keeping its prescribed successor preserves the infinite-play guarantee of Lemma~\ref{lem:segment}.

It remains to see what happens when a play leaves a region. Original terminals take precedence. On a continuing edge the old component's guarantee applies before the phase changes. Every inequality in the table implies $r_{L_w}<\alpha$ or, on a reset, $r_0<\alpha$. Hence the first edge out of $D$ has the required guarantee, even for a truncated component. If the edge stays in $D$ and reaches an activation, the new maximum allows every surviving arrival to enter the new $P$, even with partially spent inner counters.

To verify the last column, suppose $|Z|=w$. Every position in $D(v)$ has $r_H>\beta_{\mathrm{old}}$. This excludes $P$, $E_Y$ and resets from $S$, even at immediate reactivation. If waiting follows, the only possible survivors are
\begin{itemize}
\item an ordinary arrival from $S$, with $r_U\le\beta_{\mathrm{old}}<\alpha$, or
\item an arrival from $E_Z$, with $r_U\le r_B<\alpha$ or $r_U\le r_0<\alpha$.
\end{itemize}
Both qualify for the waiting segment at $U$. An ordinary survivor need not satisfy $r_0<\alpha$, which explains the need for this segment.

Once an infinite play in $D$ has seen an activation, it is in $P$ or $E_Y$ for the rest of that region. It cannot cross a full-$Z$ boundary. Every subsequent region change it sees strictly decreases the ordinal $\beta$ and starts it in $P$ again. Infinitely many such changes are impossible. A play entering in mid-region may cross one full-$Z$ boundary before seeing an activation. Hence the phase eventually stabilizes on each play.

In permanent waiting the only possible transfer is from the extra segment to the smaller graph. In a permanent active region all transfers between components follow
\[
 P\longrightarrow E_Y,\qquad E_Z\longrightarrow S\longrightarrow E_Y .
\]
Consequently a suffix follows a single component from a certified entry, and its guarantee makes Runner lose. The argument needs no common bound on the number of region changes on different branches.

Finally, both $P$ and $S$ may occupy copies at the same position, but $E_Y$ and $E_Z$ cannot do so because $Y$ and $Z$ are disjoint. The incoming cell already specifies the routed target. Thus an active position needs at most $2K'+2(w-1)K'=2wK'$ copies. A waiting position needs only one segment and one smaller graph, completing the simultaneous induction.
\end{proof}

\subsection{Width and effective parameters}\label{sec:parameters}

For the whole arena we take $D$ unrestricted and $\alpha$ strictly above all its ordinal ranks, which form a set. Since the regions are fixed before play, recording the target copy at each child suffices. No ordinal or region history occurs in a table.

Reserving disjoint ranges for both smaller graphs and all three segments already suffices for decidability and gives the coarser recurrence
\[
 k_0=0,\qquad k_w=2k_{w-1}+3K'=3(2^w-1)K'.
\]
We give the resulting computable parameters first, then record the saving from the simultaneous width estimate for the complexity analysis.

For Theorem~\ref{thm:width} the base values are $K_0(W,d)=1$ and $F_0(W,d,n)=n$. For $h>0$ set $V=(d+1)W$ and
\begin{align*}
 A_0&=2K_{h-1}(V,d), & B_0&=F_{h-1}(V,d,n),\\
 A_j&=3(2^V-1)A_{j-1}, & B_j&=3V(B_{j-1}+1)
 \qquad (1\le j\le d+1).
\end{align*}
The first row accounts for the two indices retained in Section~\ref{sec:adjacent}. The second covers either parity of the largest of $j$ remaining marks and supplies $N\ge3V(b+1)$ in the even step. Returning to unaugmented positions gives
\[
 K_h(W,d)=(d+1)A_{d+1},\qquad F_h(W,d,n)=B_{d+1}.
\]
The factor $d+1$ encodes the register on return to unaugmented positions. For a requested unaugmented start take register zero. This completes the proof of Theorem~\ref{thm:width}.

\begin{corollary}\label{cor:compressed}
For the original automaton let $W$ bound the ordinary bundles after serialization and the permutation construction, before the priority register. For $k>0$ one may take in~\eqref{eq:refute}
\begin{equation}\label{eq:HK}
 K=W K_k(W,d),\qquad H(n)=g_k\bigl(F_k(W,d,n)\bigr).
\end{equation}
For $k=0$ use $K=1$ and $H(n)=n$.
\end{corollary}
\begin{proof}
The finite control types at ordinary and subdivision nodes give $W$ by enumeration. If $D_{H(n)}(t)$ fails, Lemma~\ref{lem:projection} and determinacy give Defender a win in the enlarged game at $F_k(W,d,n)$. The graph of Theorem~\ref{thm:width} at $n$ restricts to offers without ticks. Composing each chain of forced replies leaves only an ordinary type and a copy to store in the $K$ slots for the original state. Unused cells admit arbitrary syntactically legal replies. Every original path of cost at most $n$ stays legal by the no-tick inequality. Subdivision preserves its parity, so it cannot be accepting. The counter-free case follows by positional determinacy.
\end{proof}

For the running time it matters that we need only $2VK'$ copies in the even step. This replaces the second row of the recurrence by
\[
 (A,B)\longmapsto(2VA,3V(B+1))
\]
for each even mark, with no change for an odd mark. There are $\lfloor d/2\rfloor+1$ even marks per level when all priorities are allowed. The two adjacent indices and the register still contribute the same factors. At an original node each fixed original state has at most $k!$ possible orders and no pending operation. Hence the outer factor $W$ in~\eqref{eq:HK} can be replaced by $\min\{W,k!\}$. We use these smaller bounds in Section~\ref{sec:size}.

\section{A finite game that keeps the tree fixed}\label{sec:arena}

Corollary~\ref{cor:compressed} makes the alphabet of reply tables finite and independent of $n$. We use the private branch test of~\cite[Section~7.1]{PW}. In each round Builder announces a letter and a complete table indexed by state, copy in $\{1,\ldots,K\}$ and offer available for that letter. Each cell contains an allowed reply occurrence and a successor copy. Inspector sees the announcement and selects a direction. The announcement and direction form one letter of the resulting word. The root entry can always be renamed 1.

Every Builder strategy unfolds to one tree of input letters and tables. Indeed a direction history determines all previous announcements by induction. Conversely a labelled tree of this kind defines a Builder strategy. In particular the node label is shared even by plays reaching the node in different states.

A nondeterministic word automaton $C$ starts in $(q_0,1)$. In state $(q,i)$ it guesses an offer and follows the reply in the corresponding table cell, provided the reply has Inspector's direction. It emits the priority, applies the \emph{original} operation vector and moves to the specified state and copy. Neither player sees its states or guesses. Let $J_n$ mean that Inspector has a strategy all of whose outcomes admit an accepting path of $C$ of cost at most $n$. The path may depend on the completed word.

\begin{proposition}\label{prop:arena}
For every $n$ we have
\begin{equation}\label{eq:game}
 D_n\ \Longrightarrow\ J_n\ \Longrightarrow\ D_{H(n)} .
\end{equation}
\end{proposition}
\begin{proof}
For any given Builder strategy, $D_n$ supplies a winning Runner strategy on its unfolded tree. Following Runner's offers against the announced replies and taking their directions produces one outcome with a successful path of $C$. So far the choice of directions depends on Builder's entire strategy.

To obtain a single strategy for Inspector, observe that the argument rules out every winning strategy for Builder. At fixed $n$ the word test becomes a nondeterministic parity test by storing the capped vector. Determinizing this test and applying determinacy to the resulting public game (Appendix~\ref{app:games}) gives Inspector a winning strategy without having to choose any path of $C$ online.

If $D_{H(n)}$ fails, a witnessing tree together with the tables of Corollary~\ref{cor:compressed} defines a strategy for Builder. An accepting path of $C$ at cap $n$ on any outcome would trace a legal even play against precisely that response graph, contradicting the refutation. Hence $J_n$ fails.
\end{proof}

\section{Finite products with counter information}\label{sec:products}

In~\eqref{eq:game} the arena and word automaton are already independent of $n$. What remains is to quantify over the cost of a path chosen \emph{after} an entire play is known. We work in a finite perfect-information turn-based arena producing a letter in each round, with total play and rounds of bounded finite length. Let $C$ be a nondeterministic parity word automaton with $s\ge1$ states, a single initial state and $\ell$ independent unguarded counters. Each transition has one elementary operation vector.

\begin{samepage}
\begin{theorem}[Word game]\label{thm:word}
It is decidable whether a designated player $P$ can ensure
\begin{equation}\label{eq:word}
 \exists n\in\N\ \exists\sigma_P\ \forall\pi\in\Plays(\sigma_P)\
 \exists\rho\text{ on the word of }\pi\quad
 \Even(\rho)\land\cost(\rho)\le n .
\end{equation}
On success one can compute a common bound and a finite-memory strategy.
\end{theorem}
\end{samepage}

The decision assertion is a special case of Colcombet's finite domination games~\cite[Section~7.9, Proposition~7.42, pp.~141--145]{HDR}. The minimized objective is the least cost of an accepting run on the completed word, with value $\infty$ on rejection. The maximized objective is the constant $\infty$, so it passes every finite second threshold. Hence $m=0$ suffices in $\exists n\,\forall m\,\exists\sigma$, and equivalence up to correction preserves the existence of a uniform bound. That argument invokes Theorem~7.35 of~\cite{HDR}, marked unpublished.

We give a direct proof based on the unconditional word game of~\cite[Lemma~5, Section~6]{PW}. Two further properties will matter here. Comparison needs a conditional path test with a strategy ensuring fairness after any prefix. The growth bound needs linear dependence on the size of the resulting strategy.

A player must summarize blocks as the letters arrive, long before the path $\rho$ is known. The summaries therefore describe sets of possible paths. When we shorten a product of summaries we must retain the profile of every path within the given cap. In the reverse direction each retained profile must have a realization on the actual block at a cost bounded independently of its length.

\subsection{Profiles and shortening}

Consider a one-state automaton with a single loop that increments one counter. Recording whether a block contains an increment gives the same idempotent summary for every nonempty block, although a block of length $r$ costs $r$. The missing information is whether a loop can be used arbitrarily often at bounded cost. An increment without a reset rules this out.

For the action part we use the global product of Blumensath et al.~\cite[Section~IV.E]{BCKPV}. A finite path has a profile consisting of its endpoints, its maximum priority (bottom for an empty path), and one label per counter in the order $0<I<R$. Label $0$ means idle throughout, $I$ means at least one increment and no reset, and $R$ means at least one reset, allowing increments on either side. When endpoints agree, concatenate by taking componentwise maxima of the labels and the maximum of the priorities. In particular $0$ says nothing about the incoming numerical value.

A matrix indexed by state pairs records the set of possible priority and counter labels for each pair. A profile in a matrix will also be called an entry. Relational multiplication over all intermediate states with the indicated joins is associative, and the diagonal of empty profiles is its identity. We may use the whole finite monoid ${\mathcal M}$ of such matrices. The exact matrix of a word contains all its path profiles, without a cap. Exact matrices multiply because transitions have no counter guards.

For computation it suffices to start with the identity and the letter matrices, closing under product and the operation $f\mapsto f^\#$ on idempotents defined below. All ideal comparisons are made in this same monoid.

The shortening operation and the two estimates below follow~\cite[Section~6.1]{PW}. A \emph{good loop} has equal endpoints and no coordinate labelled $I$. For $f^2=f$ let $D_f$ consist of its good loops and put
\[
 f^\#=fD_ff .
\]
Only entries that can pass through a repeatable loop survive this operation. The following identities allow us to apply it inside longer products.
\begin{equation}\label{eq:sharp}
 f^\#\subseteq f,\qquad ff^\#=f^\# f=f^\#,\qquad (f^\#)^2=f^\# .
\end{equation}
The inclusion $D_f\subseteq f$ and idempotence give the first two assertions, hence $(f^\#)^2\subseteq f^\#$. Conversely a witness $a d b$ with $d\in D_f$ factors as $(a d d)(d d b)$ at the level of profiles. Both factors belong to $f^\#$ since $D_f\subseteq f$ and $f^2=f$, and repeating the join leaves the label unchanged.

A matrix \emph{covers $n$} on a block if it contains the profile of every concrete path there of cost at most $n$ from zero, with arbitrary starting state. It is \emph{realizable at $c$} on the block if each of its entries is the exact profile of some concrete path on that block costing at most $c$ from zero. Coverage is preserved by products, since restricting a path to a subblock and starting from zero cannot increase cost. Realizability bounds add under products. On any reset-free stretch for a counter, the contribution from each block is at most that block's bound.

The estimates below suffice to decide the word game. We keep closer track of the two end blocks in the proof, since the resulting constants enter the bounds for comparing two automata.

\begin{lemma}[Two estimates]\label{lem:two}
Suppose $r$ consecutive nonempty blocks all have the same idempotent summary $f$.
\begin{enumerate}
\item If each covers $n$ and $r\ge s(n+1)^\ell+2$, then $f^\#$ covers $n$ on the concatenation.
\item If each is realizable at $c$ and $r\ge3$, then $f^\#$ is realizable at $3c$ on the concatenation.
\end{enumerate}
\end{lemma}
\begin{proof}
In fact $r\ge s(n+1)^\ell$ suffices for coverage~\cite[Section~6.1]{PW}. Among the $r+1$ boundaries of a cheap path two agree in state and full counter vector. An increment without reset would change that coordinate, so the intervening loop is good. Its profile $d$ and the profiles of any nonempty outside parts belong to $f$ by coverage and idempotence. If an outside part is empty, $d$ itself can stand for that factor in $fD_f f$. Repeating the label in the product leaves its join unchanged without inserting any input.

For realizability, a witness $a d b$ with $d\in D_f$ prescribes $a$ on the first block, $b$ on the last and the same loop profile $d$ on each intervening block. The concrete paths realizing $d$ may differ. A coordinate idle in $d$ receives increments only from the end blocks. In every other coordinate each intervening block contains a reset, so a reset-free stretch takes increments from at most two adjacent blocks. The cost is therefore at most $2c$, with the endpoints and all joined labels, including the maximum priority, exact.
\end{proof}

\subsection{Ideal classes}

To know how often a product can change under shortening, we order matrices by their two-sided ideals. With $x\le_{\J}y$ denoting $x\in{\mathcal M}y{\mathcal M}$, mutual comparison defines the two-sided ideal classes. Suppose two idempotents $f,g$ in one class satisfy $fg=gf=g$. They must coincide, since a factorization $f=agb$ gives
\[
 g\mathcal M\subseteq f\mathcal M\subseteq ag\mathcal M,\qquad |ag\mathcal M|\le |g\mathcal M|.
\]
Thus all three sets have the same finite size, so $f\in g{\mathcal M}$ and $gf=f=g$.

Call $f$ \emph{stable} when $f^2=f=f^\#$. By~\eqref{eq:sharp}, shortening any unstable idempotent moves it to a strictly lower class. We would like to decide once for each class whether to look for such a shortening. For that purpose all its idempotents must give the same answer.

\begin{lemma}\label{lem:stable}
Stability is constant among the idempotents of a class.
\end{lemma}
\begin{proof}
Two idempotents $f,g$ in the same class admit a factorization $f=ab$, $g=ba$. Indeed, if $g=xfy$, then $a=fyg$ and $b=gxf$ satisfy $ba=g$, $ag=a$ and $gb=b$. Thus $ab$ is idempotent. Since $f(ab)=(ab)f=ab$ and $b(ab)a=g$, it lies in the class of $f$ and the preceding observation gives $ab=f$.

Suppose $f=f^\#$. Every entry of $g=bfa$ has a witness in $b f D_f f a$. Its good loop $d$ factors through $f=ab$ as $uv$ from a state $p$ through $q$ and back to $p$, with $u$ in $a$ and $v$ in $b$. Rotating this loop gives a loop $vu$ of $ba=g$ at $q$. It is still good because the joined label is unchanged. The outside paths through $bfu$ and $vfa$ belong to $g$ since $bfa=g$. Inserting $vu$ between them thus witnesses the same entry in $g^\#$. Hence $g\subseteq g^\#$ and equality follows from~\eqref{eq:sharp}. The converse follows by symmetry.
\end{proof}

Call a class stable if all its idempotents are stable, including the vacuous case. If every member of a list and its product are in a single class, the product of each nonempty contiguous factor is in it too. Indeed the factor lies above the whole product and below each of its members.

\subsection{Long products in a stable class}

Within a stable class we can bound the cost independently of the number of blocks. The cut colouring and its injection into the class come from the archived parity-index paper~\cite[Section~6.2]{PW}, which gives a multiplier of $4^r$ for $r$ colours. Principal ideals play the same role as in the Ramsey splits of Colcombet~\cite[author's text, Lemmas~3.2--3.3]{FFT}. Below we refine this to a quadratic estimate in the number of colours and count only elements whose squares remain in the class. The coarser constant $C_0$ in the lemma suffices for decidability.

\begin{samepage}
\begin{lemma}[Cuts]\label{lem:cuts}
Suppose all members of a list and its product lie in the same class. Colour each internal cut by the pair $(p,q)$ of products to its left and right.
\begin{enumerate}
\item The product between any two distinct cuts of a fixed colour is the same idempotent for that colour.
\item If the class is stable and each member is realizable at $c$ on its block, every nonempty contiguous factor product is realizable on its blocks at $C_0c$, where $C_0=5^{|\mathcal M|^2}$.
\end{enumerate}
\end{lemma}
\end{samepage}
\begin{proof}
Within one class, inclusion of principal left ideals implies equality. Indeed, $x=ayb$ gives $\mathcal M x\subseteq\mathcal M y b$, so $|\mathcal M x|\le|\mathcal M y|$. Interchanging $x,y$ gives equality of sizes. The same holds for right ideals.

For a product $u$ between two cuts of colour $(p,q)$ we have $pu=p$ and $uq=q$. Hence $\mathcal M p=\mathcal M u$ and $u\mathcal M=q\mathcal M$ by inclusion. For any two such products $u,v$ we may therefore write $u=hp$ and $v=qk$. Then
\[
 uv=hpv=u,\qquad uv=uqk=v .
\]
Thus $u=v$, and taking $v=u$ gives $u^2=u$.

Suppose now that the class is stable and each block is realizable at $c$. A reset-free stretch crossing into a new piece can use only the increments before the first reset there. We keep track of these increments as well as the cost of the whole path.

For a nonempty factor let $r$ count the distinct colours of its internal cuts, always using the colours of the \emph{original list}. We prove by induction on $r$ that each entry of the factor product has a realizing path $\rho$ with
\[
 \cost(\rho)\le\gamma(r)c,\qquad \gamma(r)=1+\frac{r(r+1)}2 .
\]
On the \emph{same path}, each counter receives at most $(r+1)c$ increments before its first reset, or over the whole path if it never resets.

For $r=0$ there is just one block. Otherwise let $(p,q)$ be the colour of the first internal cut. We split the factor at all its internal cuts of this colour. The first piece is one block and every other piece has at most $r-1$ internal colours. Let $a,b$ be the products of the first and last pieces. If the colour occurs just once, we factor the chosen entry through $ab$.

If the colour recurs, the intervening pieces have a common idempotent product $f$. The prefix $p$ at the first occurrence ends in $a$, and the suffix $q$ at the last begins with $b$. Thus $\mathcal M p=\mathcal M a$ and $q\mathcal M=b\mathcal M$. Since $pf=p$ and $fq=q$, we obtain $af=a$ and $fb=b$. The factor product is $afb$ by idempotence, so stability gives
\[
                         afb=a(fD_f f)b=(af)D_f(fb)=aD_f b .
\]
Consequently we can prescribe the same good loop profile $d\in D_f$ on every intervening piece. Repeating $d$ preserves the endpoints, the maximum priority and all counter labels.

In both cases the first piece costs at most $c$, and induction supplies paths for the prescribed entries on all other pieces. In any one coordinate the intervening pieces are either all idle or all contain a reset. Before the first reset we therefore pay at most $c$ on the first piece and at most $rc$ on one further piece. Any reset-free stretch receives increments from at most two pieces. The first contributes at most $\gamma(r-1)c$, and from the second we use only its initial reset-free part, costing at most $rc$. The two bounds add up to $\gamma(r)c$.

To count the colours, let $J$ be the given class. The whole product $t$ satisfies $t=pq$ at each cut $(p,q)$. Thus $p\mathcal M=t\mathcal M$ and $\mathcal M q=\mathcal M t$ by inclusion.

For each right ideal $I=q\mathcal M$ occurring at a cut, choose one such suffix $q_I$. As $\mathcal M q_I=\mathcal M t$, we have $q_I=a_I t$ for some $a_I$. Left multiplication by $a_I$ maps $t\mathcal M$ onto $I$, hence bijectively since the sizes agree. We encode $(p,q)$ by $x=a_Ip$. Its right ideal $x\mathcal M=a_I t\mathcal M=I$ puts $x$ in $J$ and determines which bijection to invert to recover $p$. Any other suffix with this ideal has the form $q'=qb'$. If $pq'=t$, then $tb'=t$, and $q\in\mathcal M t$ forces $q'=q$.

For the numerical estimate below we can count just
\[
                  d(J)=|\{x\in J:x^2\in J\}|.
\]
Indeed for the code $x=a_Ip$ we have $\mathcal M x=\mathcal M p$ by inclusion and equal sizes, and $x\mathcal M=q\mathcal M$. Thus $p=ux$ and $q=xv$ for some $u,v$. Now $t=ux^2v$ puts $x^2$ between $t$ and $x$ in the ideal order, so $x^2\in J$. Hence $r\le d(J)\le |J|$. Since $\gamma(r)=1+r+\binom r2\le 2^r$, the multiplier is at most $2^{|J|}\le C_0$.
\end{proof}

\section{Eliminating the common bound}\label{sec:word}

The estimates of Section~\ref{sec:products} concern a factorization of a completed word. In the game, the player $P$ must decide whether to shorten a product before the next letter is known. Each shortening moves the product strictly down in the ideal order. We can thus assign the decisions to successive classes without storing the intervening blocks.

\subsection{Summaries chosen during play}

Following~\cite[Sections~6.3--6.5]{PW}, we assign one stage to each of the $p$ ideal classes in a linear order with strictly higher classes first. The first stage receives the exact matrix of each new letter, and each later stage receives emissions from its predecessor. A stage appends each arrival to a list, initially empty, and takes the first applicable action below.
\begin{enumerate}
\item If the product lies outside the stage's class, emit the product and clear the list.
\item If the class is stable, retain the list.
\item Otherwise player $P$ may retain the list or choose a shortening. For the latter the list must factor as $A F_1\cdots F_r B$, with $r\ge3$ and the $F_i$ nonempty lists of common idempotent product $f$ in this class. Emit $(\prodof A) f^\#(\prodof B)$ and clear. Either outside list may be empty.
\end{enumerate}
Emissions pass immediately to the next stage within the same round. At stage $j$ each arriving class has index at least $j$, by induction. The product lies below every member, so if it stays in the stage's class then all members are there too. An ordinary emission goes strictly later, as does a shortening by Lemma~\ref{lem:stable} and the strict drop of $f^\#$. In particular the final stage cannot emit, and each stage receives at most one arrival per round.

The list itself may be long. To decide which outputs are legal it suffices to record its product, an emptiness bit and the states of finite tests.

For $x\in{\mathcal M}$ let $P_x=\{w\in{\mathcal M}^*:\prodof w=x\}$. The nonempty factors of product $f$ form the language $H_f=P_f\cap{\mathcal M}^+$. For each eligible triple $x,f,y$ the test for permission to emit $xf^\#y$ recognizes
\begin{equation}\label{eq:lists}
 P_x\,H_f H_f H_f\,P_y .
\end{equation}
Indeed $H_fH_f\subseteq H_f$ by idempotence, so all middle factors after the second can be merged into the third~\cite[Section~6.3]{PW}. Conversely, three factors already suffice for permission. A finite automaton guesses the cuts, multiplies within each part and checks nonemptiness where required. The stage tracks the subset of possible states and resets it on clearing. The arena stores neither a factorization nor the list. The strategy proving coverage below will still select a sufficiently long factorization from the history.

At round end the pending intervals partition the input prefix in chronological order if we read them from the last stage back to the first, in list order at each stage. Indeed each emission merely appends the entire pending interval, including its new arrival, to the list at the next stage. Whenever stage $j$ emits, stages $1,\ldots,j$ have all emitted that round and are empty at its end. From any cut where these stages are empty, successive arrivals at $j$ cover consecutive nonempty blocks starting at the cut. Infinitely many arrivals therefore exhaust the tail.

\subsection{A finite winning condition}

This partition lets us ask for one path through the prefix followed by good loops on successive groups of blocks. Player $P$ controls the summary choices after each letter as well as the original moves. The record of a round includes the arriving matrices and the final stage data. On these records we require both of the following conditions.
\begin{description}[style=nextline]
\item[$\Fair$.] At every unstable stage, infinitely many arrivals imply infinitely many emissions.
\item[$\Cut$.] There are a stable stage $j$ and a round-end cut, possibly the start, with stages $1,\ldots,j$ empty. After the cut, stage $j$ never emits and receives infinitely many arrivals. Multiply the prefix summary at the cut, in chronological order, by the product of a finite, possibly empty, initial part of the subsequent stream at $j$. This matrix must contain a path from the initial state to some $q$. The remaining stream must split into infinitely many finite nonempty groups, each with a product containing a good loop at this same $q$ with nonbottom even maximum priority.
\end{description}
The first condition is a Boolean combination of infinite-occurrence tests. For the second, a nondeterministic B\"uchi test guesses the cut and stage, the end of the initial part, $q$ and successive group ends. It multiplies in finite control, forbids later emissions at $j$ and signals acceptance at each successful nonempty group end. Infinitely many signals ensure infinitely many arrivals. These guesses are private to the word test. Appendix~\ref{app:games} makes the combined test deterministic and solves the resulting finite parity game.

The first stage always receives letters, so there is a largest stage $j$ with infinitely many arrivals. It emits only finitely often, whereas every earlier stage must emit infinitely often for the letters to reach $j$. Thus $\Fair$ holds exactly when $j$ is stable, and $\Cut$ implies $\Fair$. A parity monitor for $\Fair$ emits $2i$ if the deepest stage $i$ reached in the round is stable and $2i-1$ otherwise. Keeping $\Fair$ explicit will matter when we exempt some plays from the path test.

\subsection{From a common bound to the finite game}

Suppose~\eqref{eq:word} holds at $n$. Player $P$ follows the given strategy on original moves. Unless the class drops, an unstable stage retains its list until it admits a shortening with at least
\[
R=\max\{3,s(n+1)^\ell\}
\]
equal idempotent factors, then uses such a shortening. The history determines the list, and~\eqref{eq:lists} permits this output. If a list stays in class $J$ for $d(J)R+1$ internal cuts, some colour occurs at least $R+1$ times. Consecutive occurrences delimit $R$ adjacent factors of the same idempotent product by Lemma~\ref{lem:cuts}. This forces an emission and proves $\Fair$. By the strengthened estimate in the proof of Lemma~\ref{lem:two} every summary covers $n$ on its block, including after any number of shortenings.

On a given outcome consider a promised cheap accepting run. The last recurrent stage is stable by $\Fair$. The cut just after its last emission, or the initial cut if there was none, leaves that stage and all earlier stages empty. Some state and complete vector recur infinitely often at subsequent block boundaries. Starting after the last priority greater than the largest recurring one, we can space these recurrences so that each intervening group contains that recurring maximum. The loops are good by equality of the vectors, and their maxima are even. Coverage gives the initial path and all the group entries required by $\Cut$. Only the witnesses to $\Cut$ depend on the completed run.

\subsection{Extracting a common bound}\label{sec:extract}

For a finite-memory winning strategy in the summary game we contract each round to an edge. Let $Q_0$ count the reachable configurations of this strategy graph at round boundaries, including the original control, list tests, objective monitor and strategy memory. Bounding each unstable list separately would introduce a factor $Q_0+1$ at every unstable stage, as in the archived proof~\cite[Section~6.6]{PW}. Yet a configuration cannot occur in two blocks of one uncleared unstable list. The opponent could otherwise repeat the intervening walk, forcing infinitely many arrivals without an emission. By counting configurations on the actual input intervals we pay a single factor $Q_0$.

For a finite interval $X$ of input rounds, $S(X)$ denotes the set of strategy graph configurations immediately \emph{before} its rounds. At a specified end cut, $S^+(X)$ includes also the configuration at the cut, so $S^+(\varnothing)$ there is a singleton. For a stable class $J$ let $\eta(J)=\gamma(d(J))$, the multiplier for a retained factor from the proof of Lemma~\ref{lem:cuts}. With $J_i$ the class of stage $i$, we put
\begin{equation}\label{eq:ci}
 C_0'=1,\qquad C_i'=C_{i-1}'\begin{cases}
 1+\eta(J_i) & J_i\text{ stable},\\
 1 & J_i\text{ unstable}.
 \end{cases}
\end{equation}

\begin{fact}[Realization on an interval]
Every emission or nonempty factor of a retained list at stage $i$, on its actual interval $X$, is realizable at $C_i'|S(X)|$. At any cut the pending product of stages $i,i-1,\ldots,1$ on their joint interval $X$ is realizable at $C_i'|S^+(X)|-1$.
\end{fact}
\begin{proof}
At an unstable stage $i$ the disjointness just described holds even for the block that clears the list. Indeed, if a configuration before a round of one block recurs before a round of a later one, the intervening walk includes the last round of the earlier block, hence an arrival at $i$, but no emission there. The strategy memory agrees at the endpoints, so the opponent can repeat the walk indefinitely in violation of $\Fair$.

This is why $S$ omits the final endpoint. A clearing in the last round of the later block could make a walk through that round fair. For a list still pending, the same argument separates its sets $S$ from \emph{every} subsequent boundary through the current cut, starting just after the last arrival.

We prove the bounds by induction on $i$. Incoming blocks satisfy the first bound with $C_{i-1}'$, starting with letters of cost at most one. At an unstable stage we can add these costs over disjoint sets. Even a shortened output is contained in the ordinary product on the same blocks, since $f^\#\subseteq f=f^r$ in any witness to~\eqref{eq:lists}.

At a stable stage each incoming block in $X$ costs at most $C_{i-1}'|S(X)|$. A retained factor thus costs at most $\eta(J_i)C_{i-1}'|S(X)|$. An emission adds at most the cost of the one arrival that takes the product out of the class, giving the factor $1+\eta(J_i)$ in~\eqref{eq:ci}.

For the pending product the empty product at stage zero costs zero. Decompose its interval at stage $i$ as $X=YZ$, where $Y$ is the list of stage $i$ and $Z$ the pending interval of the earlier stages. If $i$ is unstable, $S(Y)$ and $S^+(Z)$ are disjoint by the cycle argument, even when $Z$ is empty. The cost is then at most
\[
 C_{i-1}'|S(Y)|+C_{i-1}'|S^+(Z)|-1
 \ \le\ C_i'|S^+(X)|-1 .
\]
If $i$ is stable, the retained factor $Y$ costs at most $(C_i'-C_{i-1}')|S(X)|$. Adding the inductive bound for $Z$ yields the same inequality since $S^+(Z)\subseteq S^+(X)$.
\end{proof}

We can now realize the witnesses to $\Cut$ on the input itself. The chosen initial part of the stream at $j$ belongs with the prefix. If it is nonempty we move the cut to the end of its last arriving round, when stages $1,\ldots,j-1$ are empty and stage $j$ has not emitted since the original cut. The extended prefix summary is therefore the complete pending product there, realizable at $C_p'Q_0-1$. Each later group is a factor of a retained list at the stable stage $j$, of cost at most $(C_j'-C_{j-1}')Q_0\le C_p'Q_0-1$.

The common endpoints allow us to concatenate these realizations. On a reset-free stretch for any coordinate, complete intervening good loops are idle in that coordinate. Only the two end blocks supply increments. Consequently the common cap
\begin{equation}\label{eq:number}
                     n=2(C_p'Q_0-1)
\end{equation}
suffices. Since the maxima of the finite groups are even and their largest recurring value is the largest recurring path priority, the concatenation is accepting. Player $P$ can simulate the summary choices internally, so every opposing play lifts to the fixed auxiliary strategy and admits such a path. This completes the proof of Theorem~\ref{thm:word}.

For a stable class $J$ of size $t\ge1$ we have
\[
 1+\eta(J)\le 2+\frac{t(t+1)}2\le 1+2^t\le 3^t .
\]
The middle inequality uses $\gamma(t)\le 2^t$ from the proof of Lemma~\ref{lem:cuts}, and the last follows by expanding $(2+1)^t$. Since the classes partition the monoid, $C_p'\le 3^{|\mathcal M|}$. Thus a cap of $2(3^{|\mathcal M|}Q_0-1)$ suffices.

Whenever all classes are stable we may replace $Q_0$ by one in~\eqref{eq:number}. The interval induction works with both cardinalities replaced by one throughout, since only the unstable steps need disjointness. This includes $p=1$, as the identity is stable. We thus recover the coarser estimate $2(p+1)\max\{3(Q_0+1),5^{|\mathcal M|^2}+1\}^p$ in all cases. For $p\ge2$ two factors of the maximum already cover $Q_0$ and $C_p'$ separately.

To compare two automata we shall require an accepting path only on outcomes satisfying a regular condition. Fairness must still hold on \emph{every} outcome, even when that condition fails.

\begin{samepage}
\begin{corollary}[Conditional word test]\label{cor:conditional}
Let $W_n$ mean existence of a path as in~\eqref{eq:word}. For any regular condition $T$ on the original rounds,
\[
 \bigl(\exists n\quad P\text{ wins }(\neg T\lor W_n)\bigr)
 \quad\Longleftrightarrow\quad
 P\text{ wins }\bigl[\Fair\land(\neg T\lor\Cut)\bigr]
\]
in the sense that only the game on the right has summary moves. The bound on the left is effective. The legal summary choices, updates and events depend only on the preceding device state and the current letter of $C$. From every finite history, $P$ can ensure $\Fair$ on all continuations.
\end{corollary}
\end{samepage}
\begin{proof}
The guard changes only the objective. The retention policy ensures $\Fair$ on every outcome and the cheap path supplies $\Cut$ whenever $T$ holds. Conversely, the strategy graph counted by $Q_0$ in Section~\ref{sec:extract} now includes the deterministic guard monitor. The walk repeated in the interval proof may violate $T$, which is why fairness must remain unconditional. The resulting bounds apply to every prefix. Only the final realization at a cut requires $T$, and gives~\eqref{eq:number} on those outcomes. Simulating the summary choices internally projects the strategy to the original game.

After any given prefix, $P$ can resume play by shortening whenever possible at every unstable stage. After a last emission, infinitely many arrivals there would give a growing list in one class $J$. The list already pending is an actual finite list, whatever the earlier choices. Among $3d(J)+1$ internal cuts some colour occurs four times. The three intervening factors have the same idempotent product by Lemma~\ref{lem:cuts}. This forces an emission, a contradiction. The argument works at every stage simultaneously and uses no coverage assumption about the prefix.
\end{proof}

\subsection{Uniform boundedness on trees}\label{sec:decision}

Returning to the tree, we can now choose the cap after constructing the arena. The width determines the alphabet of tables, while the winning strategy in the word game determines the cap.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
After normalization, the bundle width $W$, counter count $k$ and largest priority $d$ determine $K,H$ by Section~\ref{sec:parameters}. The finite arena of Section~\ref{sec:arena} and its private word automaton are therefore available before any cap is chosen. By Proposition~\ref{prop:arena}, some $D_b$ holds exactly when some $J_n$ holds. Theorem~\ref{thm:word} decides the latter with Inspector as $P$. On success, equations~\eqref{eq:ci}--\eqref{eq:number} give $n$, and~\eqref{eq:game} gives the required cap $H(n)$.

All operations terminate on finite data. The recurrences remove a level or one of finitely many marks. All matrices are sets of profiles over finite alphabets, and ideal membership is tested by enumerating two multipliers. Only finitely many list tests and finite word monitors are required. The ranks, domains and sets $U_i$ prove existence of response tables on a given tree. The algorithm ranges over the finite alphabet of all tables of the indicated width and never computes those ranks or sets.
\end{proof}

In fact the automaton alone determines an a priori cutoff. If $Q_*$ counts all round-boundary vertices of the deterministic parity product for the final game, a positional winning strategy there has $Q_0\le Q_*$. With $C_p'$ given by~\eqref{eq:ci}, condition~\eqref{eq:main} is equivalent to $D_{H(n_*)}$ for
\[
n_*=2(C_p'Q_*-1).
\]
Indeed the recurrence and $D_n$ are monotone, so fixed-cap universality and binary search up to $H(n_*)$ give the least cap.

\begin{corollary}[Regular counterexamples at each cap]\label{cor:regular}
If~\eqref{eq:main} fails, then for every $b$ one can compute a regular tree $t_b$ failing $D_b(t_b)$.
\end{corollary}
\begin{proof}
Since $D_{H(b)}$ fails, so does $J_b$. In the fixed-$b$ game of Section~\ref{sec:arena} Builder therefore has a computable finite-memory winning strategy by Appendix~\ref{app:games}. Unfolding its graph of round-boundary memories along the two directions and retaining the announced letters yields a regular tree. If Runner won there at cap $b$, tracing that strategy against the same tables would give a successful word path on some outcome, contradicting Builder's win.
\end{proof}

\begin{observation}[The witness depends on the cap]
In the waiting example, a leftmost branch starting with $a^{n+1}b$ defeats cap $n$. Every individual tree has finite cost, so no one tree can serve for all caps in Corollary~\ref{cor:regular}.
\end{observation}

\section{Domination with alternation on both sides}

Section~\ref{sec:decision} treated the set of all trees. For Theorem~\ref{thm:compare} we need a common left bound on each right sublevel. We first put all three presentations in the same form at each fixed threshold. This preserves the original levels, which we will also need when minimizing a cutoff.

\subsection{Exact sublevels for checked B and dual S}\label{sec:variants}

A check reports a counter's current value without changing it. In the \emph{checked B} convention the cost is the supremum of reported values, with empty supremum zero. Instructions on a move follow their specified order, a check-reset being a check followed by a reset. Distinct coordinates can be interleaved in any fixed order respecting the order within each coordinate. We translate these machines to the all-values convention by accounting only for increments that may still be reported.

An accounting bit for each counter starts on. While it is on, each increment is copied unless Runner switches the bit off just before the increment. Switching it off suppresses that increment and all subsequent ones until a reset clears the counter and restores the bit. A check succeeds exactly when the bit is on.

For a winning checked strategy at $n$, accounting can stop at the first increment that would take the true count above $n$ after each reset or the start. No compatible continuation can check this counter before its next reset, since its true count cannot decrease in the meantime. Conversely every check reached by a winning accounting strategy has its bit on, so the stored value at that check is exact. Forgetting the accounting decisions gives a winning checked strategy. Only the choice of strategy uses $n$, since the option to stop is always available.

In the translation of \emph{S sublevels} by duality we use the same bits to certify a single small report. In the original S game a play has value zero on parity failure and otherwise the infimum of the checked values, with empty infimum $\infty$. Let $S(t)$ be the supremum over Runner strategies of the infimum over compatible plays. The uniform \emph{upper} bound in question is $\exists n\,\forall t\,S(t)\le n$.

At fixed $n\in\N$, discreteness gives $S(t)>n$ exactly when Runner can force even parity and all checks greater than $n$. This game is determined by storing the vector saturated at $n+1$ and using a losing sink for a failed check. Its complement is a strategy for Defender forcing on each play odd parity or a check at most $n$. We take the dual after replacing Boolean constants by sinks. In particular immediate success for the original Runner with no reports has S value $\infty$.

The dual exchanges the players and adds one to the priorities. Its accounting rule allows the new Runner to enter an accepting idle sink at an enabled check and ignores checks while accounting is off. Stopping at the first excess increment leaves every cheap check available as a witness. A play without one must win by flipped parity. Conversely an accepting sink reached within cap $n$ certifies an accurate checked value at most $n$, and on paths avoiding the sink the flipped parity must hold. After a witness the projected strategy can continue arbitrarily in the dual game. Thus the all-values translation recognizes precisely $\{S\le n\}$ at every threshold, including zero.

Both translations place extra choices after the selected occurrence, on unary subdivisions. Under duality we exchange disjunction and conjunction before distributing to obtain offers and replies. Both machines in a comparison use the same chain length, with idle steps of priority zero padding shorter instructions. Each unary depth has a fixed round type with a forced direction. Only original binary nodes carry input choices, so the width proof applies and a direction history still specifies a single input node. Neither construction uses saturation or numerical tests in transitions. To return a counter-free automaton on the original alphabet, substitute the finite transition formulas down to the next binary node, carrying the maximum priority through each chain.

\begin{samepage}
\subsection{One right sublevel against every left cap}

A failure of domination requires one right cap $m$ that works against \emph{every} left cap $n$, although the witnessing tree may change with $n$. For fixed $m$ the right sublevel is regular. The problem is to recognize, without knowing $m$, whether any such sublevel defeats every left cap.

\begin{theorem}[Boundedness preorder]\label{thm:compare}
Given two one-way alternating B-parity automata $A,B$ on full infinite binary trees over a common finite alphabet, with arbitrary finite numbers of independent unguarded counters, the boundedness preorder $f\preceq g$ of~\eqref{eq:preorder} and its induced equivalence are decidable. Here $f,g$ are the respective values. If domination holds, one can compute a left cap from each right cap. If it fails, one can compute $m$ such that $f$ is unbounded on $\{g\le m\}$ and, for each $n$, a regular tree in this set with $f(t)>n$. Either side may also be a checked B or dual S sublevel presentation.
\end{theorem}
\end{samepage}

In the waiting example we could read off both costs from a single prefix length. With alternation, two histories reading the very same prefix may require different offers. This is where the restrictions in~\cite[Theorem~4.32]{VB12} and~\cite[Corollary~8.11]{HDR} matter.

\begin{example}[Two histories at the same child]
For $k\ge3$ consider one state of priority zero with $k$ counters. On $a$, Runner offers two distinct counters and Defender chooses one to increment and independently chooses a direction. Other counters idle. Every other letter resets all counters in both directions. If $r_a(t)$ is the supremum of lengths of consecutive $a$-blocks on branches, the value is
\[
        \left\lceil r_a(t)/(k-1)\right\rceil .
\]
Indeed Defender can follow a chosen branch and increment among the first $k-1$ counters, which meet every pair. Conversely Runner can offer two counters of least value. Before an increment raises a counter to $z$, at least $k-1$ counters had value at least $z-1$. The block has therefore used at least $(k-1)(z-1)+1$ increments. Finite subblocks suffice also for infinite suprema.

For $k=3$ on the left and $k=4$ on the right the least sufficient cap at $m$ is $\lceil 3m/2\rceil$, attained by $3m$ initial levels of $a$ followed by $c$ forever. Counting $b$ instead on the right destroys domination already at $m=0$.

Now consider the three-counter machine at cap one. Two histories at the same child can have vectors $(1,0,0)$ and $(0,1,0)$. On another $a$ the only safe pairs are respectively $\{2,3\}$ and $\{1,3\}$. Corollary~\ref{cor:compressed} bounds the copies needed for a refutation. It gives no corresponding bound on the offers needed for acceptance.
\end{example}

We shall need to extend \emph{any} finite right trace along \emph{any} subsequent sequence of directions. To arrange this we start with total formulas, apply the exact translations above and totalize both automata on a common subdivision. Only now, after any dualization, do we pad the automaton in the right role. Each offer of $B$ gains a fresh occurrence in each available direction leading idly to an accepting sink. The sink loops idly in every available direction, with just the forced direction at a unary node. All occurrences retain their identities. Runner can tolerate the extra replies at every cap, and restricting replies recovers the original strategy.

\subsection{Eliminating the left cap}\label{sec:comparison}

For a given right cap $m$ we allow any integer $L\ge(m+1)^{k_B}$, where $k_B$ counts the right counters. There are then enough copies to distinguish all capped vectors, but we impose no interpretation on the copy names. Let $K,H$ be the bounds for $A$ from Corollary~\ref{cor:compressed}. In the \emph{base game} Builder announces an input letter, the $K$-copy left reply table of Section~\ref{sec:arena} and an $L$-copy right table. Inspector then chooses a direction. Each cell indexed by a right state and copy gives an offer and a successor copy for \emph{each} occurrence in the offer. Legality of a table is purely syntactic.

A right trace starts in the initial state and copy 1. At each step it follows any occurrence matching the chosen direction and takes its prescribed state and copy. Let $T_m$ require that \emph{every} right trace be even and respect cap $m$. This condition is regular at fixed $m,L$. One can guess a violating trace, using the bounded vector to detect overflow or testing odd parity. Padding guarantees continuation after overflow. The left automaton $C$ reads only the input letter, left table and direction. Its offer guesses in $W_n$ remain private.

Recall that $D_n(t)$ concerns one tree and $D_n$ quantifies over all trees. For the left automaton we now restrict that quantifier to $\{t:g(t)\le m\}$, writing $D_n^m$ for the resulting implication in~\eqref{eq:preorder}. Let $J_n^{m,L}$ mean that Inspector wins $\neg T_m\lor W_n$ in the base game. For every admissible $L$,
\begin{equation}\label{eq:sandwich}
        D_n^m\ \Longrightarrow\ J_n^{m,L}\
                   \Longrightarrow\ D_{H(n)}^m .
\end{equation}
For the first implication, the announcements of any Builder strategy unfold along direction histories to a single tree. If $T_m$ fails on any branch, Inspector has a successful outcome. Otherwise the right tables implement an $m$-winning strategy on that tree, since each play following the occurrences chosen by Defender is among the tested traces. By $D_n^m$ there is a left winning strategy. Following it against the displayed replies and selecting their directions produces an outcome witnessing $W_n$. Thus Builder cannot force the complement, and fixed-cap determinacy gives Inspector a single winning strategy.

Conversely suppose $g(t)\le m$ and $f(t)>H(n)$. The left tables of Corollary~\ref{cor:compressed} preclude $W_n$. On the right a positional strategy in the cap-$m$ product on $t$ needs at most $(m+1)^{k_B}$ copies per state, one per bounded vector, with zero named 1. Each reachable occurrence routes to its updated vector, since none can overflow. Arbitrary legal entries complete the unused cells. Together these tables give Builder a strategy satisfying $T_m$ and precluding $W_n$ on every branch.

The two outer terms of~\eqref{eq:sandwich} have the same right cap. Thus $\exists n\,D_n^m$ is equivalent to $\exists n\,J_n^{m,L}$. Corollary~\ref{cor:conditional} with guard $T_m$ now adds Inspector's summary moves after the direction. Complementing this determined game gives, for the same fixed $m$ and \emph{each} eligible $L$,
\begin{equation}\label{eq:fixedright}
 \forall n\ \neg D_n^m
 \quad\Longleftrightarrow\quad
 \text{Builder wins }\ \bigl[\Fair\Longrightarrow(\neg\Cut\land T_m)\bigr].
\end{equation}
In the base game the direction history determines a node of the input tree. In the \emph{extended game} of~\eqref{eq:fixedright}, two reactions with the same direction may differ in Inspector's summary choices. Builder can use that difference in the next announcement. A strategy here therefore unfolds to a tree of reactions, and projecting it onto directions could assign two different letters to one node. We will return to the base game when we need an actual counterexample tree.

\subsection{Removing the right cap}\label{sec:remove-right}

The left cap has disappeared, but the right tables may still need arbitrarily many copies. What does a winning Builder strategy in~\eqref{eq:fixedright} guarantee on a \emph{finite} prefix? A counter overflow is already visible there, whereas a parity violation requires an infinite trace.

Every finite right trace of such a strategy respects $m$, even on an unfair outcome. Indeed, Inspector can keep the public prefix through that trace and force a fair continuation by Corollary~\ref{cor:conditional}. Padding extends the same trace along the new directions. An overflow would persist as a violation of $T_m$ on the fair outcome. Only the parity requirement remains conditional.

For instance, suppose every waiting step increments a counter, departure leads to an idle sink and fairness requires eventual departure. Every finite wait has a fair continuation. The infinite wait is unfair, yet its cycle precludes a common bound on the fair outcomes. To recover a bound from a finite graph we must therefore exclude increment cycles without resets even on unfair paths.

Call the input letter, left table, direction, summary choices and resulting events the \emph{public data}. Both players also see the right tables. Replacing those tables changes neither the menu of reactions for Inspector nor the truth of $\Fair,\Cut$ on a fixed sequence of public data. For one right trace let $E$ denote even parity and define
\begin{equation}\label{eq:streett}
 \mathsf{Streett}_B=
 \bigwedge_{j=1}^{k_B}
  \bigl(\operatorname{Inf} I_j\Longrightarrow\operatorname{Inf} R_j\bigr),
\end{equation}
where $I_j,R_j$ here denote increments and resets of the original right coordinate $j$ and $\operatorname{Inf}$ means infinitely many occurrences. Let a complete deterministic parity monitor with $h$ states, initial state 1 and transition map $\delta$ recognize
\begin{equation}\label{eq:trace}
        \mathsf{Streett}_B\ \land\ (\Fair\Longrightarrow E).
\end{equation}
Its letters are $(u,v)$, with $u$ the right priority and action vector and $v$ the public fairness events. This is a Boolean combination of recurrence tests. Neither the alphabet $D$ of $u$ nor the monitor depends on a cap or copy count.

At a round start with monitor state $s$, Builder knows the right letter $u$ of each proposed occurrence. The public event data $v$ are still unknown. Even two reactions with the same direction may give different $v$'s. The order of information is
\[
 \underbrace{\text{offer and routes }(s,u)}_{\text{Builder}}
 \quad\longrightarrow\quad
 \underbrace{\text{direction and summaries }v}_{\text{Inspector}}
 \quad\longrightarrow\quad
 \underbrace{\delta(s,(u,v))}_{\text{next round start}} .
\]
It therefore suffices to send the pair $(s,u)$ to the child, which will know $v$. In the extended arena we reserve $h'=1+h|D|$ right copies, one initial copy and one per pair, and give Builder the objective
\begin{equation}\label{eq:finalgame}
       (\Fair\Longrightarrow\neg\Cut)\quad\land\quad
       [\,\text{all matching right traces satisfy~\eqref{eq:trace}}\,].
\end{equation}
Call this game $\mathcal G$. Failure of the second conjunct is recognized by guessing a trace following the displayed offers and copies and testing the complement of~\eqref{eq:trace}. Determinizing this word test before combining it with the public condition makes the game finite and effective, with the trace guesses private.

We shall use the following finite graph argument~\cite[extended text, Appendix~I.F]{BCKPV} twice, first for the right cap and then for stabilization.

\begin{fact}[Bound between resets]
Let a finite graph have $M$ vertices reachable from its start, with one elementary operation per edge on a coordinate initially zero. On the reachable subgraph we delete the reset edges and give increments weight one and idles weight zero. The coordinate is uniformly bounded on finite paths from the start exactly when the remaining graph has no positive closed walk. In that case its maximum is the longest path weight in the acyclic graph of strongly connected components, allowing every starting component, and is at most $M-1$.
\end{fact}
\begin{proof}
A positive closed walk could be reached in the original graph and repeated arbitrarily often. This is why reachability is taken before deleting resets.

In the absence of such a walk every edge internal to a remaining component has weight zero. Each interval since the last reset or the start, including an unfinished interval, projects to a path of components. Conversely any such path can be reached in the original graph and followed by joining its successive edges inside the components. The prefix can only increase the attained count.
\end{proof}

To remove a cap we will use positionality on a possibly infinite tree of reactions. Recovering a cap in the converse direction requires the finite graph of a winning strategy, where the bound between resets applies.

\begin{lemma}\label{lem:right}
Builder wins $\mathcal G$ exactly when for some $m$ and $L\ge(m+1)^{k_B}$ Builder wins the extended game on the right of~\eqref{eq:fixedright}.
\end{lemma}
\begin{proof}
Suppose first that Builder wins the capped game. The strategy unfolds into a tree of round starts with one child for each complete reaction of Inspector, consisting of a direction and the entire legal sequence of summary choices. We retain the letters and left tables. The original right tables are recoverable at each node from the fixed strategy.

On this tree a controller chooses an offer at the current node and right state. The opponent then selects a child and any occurrence matching that child's direction. The occurrence supplies the next state and $u$, the child supplies $v$, and the objective is~\eqref{eq:trace}. With the old copy as memory the original tables already win this game. Indeed, the prefix bound ensures~\eqref{eq:streett} on every outcome, since infinitely many increments after a final reset would exceed $m$. On fair outcomes $T_m$ also gives $E$. The public implication in~\eqref{eq:finalgame} holds throughout the tree.

On the product of this tree game with the monitor, positional determinacy gives a single winning controller whose offer depends only on the node, right state and monitor state. Builder now uses the delayed update above. Copy 1 at the root uses the initial monitor state. At any other reached cell, the incoming copy $(s,u)$ and the preceding public event data $v$ determine the current state $s'=\delta(s,(u,v))$. The cell uses the positional offer at that state. At every node each occurrence is routed with the current monitor state and its own new right letter. Unused cells are filled arbitrarily.

Inductively every matching trace follows the positional controller. Although Inspector sees different tables, every reaction to them remains a child of the old history tree because the menu depends only on the left letter and the device state. Thus the public guarantee persists and Builder wins $\mathcal G$.

Conversely, a win in $\mathcal G$ gives Builder a finite-memory strategy. Let $Q$ count its reachable round-start configurations, including the arena, deterministic objective monitors and all strategy memory. Each complete reaction gives one edge. In the product with one right trace, a vertex adds a state in $Q_B$ and a copy in $\{1,\ldots,h'\}$. Each edge selects a matching occurrence, records its actions and updates the state and copy. Starting with the initial right state and copy~1, the reachable part has size at most
\begin{equation}\label{eq:rightcap}
                         M=Q\,|Q_B|\,h'.
\end{equation}
Every infinite path from the start is a possible outcome with a consistent trace, including paths obtained by repeating a cycle.

A positive closed walk after deleting resets of coordinate $j$ would therefore violate~\eqref{eq:streett}, regardless of fairness. The lemma on bounds between resets gives a bound of $M-1$ for every count. Since padding extends every finite trace, the component calculation yields the exact maximum for each coordinate.

Let $m$ be the largest of these maxima, or zero with no counters, and put $L=\max\{h',(m+1)^{k_B}\}$. Builder fills the extra cells with arbitrary legal entries and simulates the old strategy ignoring them. No trace from copy 1 leaves the original copies, and every reaction was legal before. On fair outcomes all traces are even, their cost is at most $m$, and $\Cut$ fails. This is the required win.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compare}]
The negation of domination is
\[
           \exists m\ \forall n\ \exists t\quad
             [g(t)\le m\ \land\ f(t)>n].
\]
For a fixed $m$ the inner quantifiers say exactly that Builder wins the extended game in~\eqref{eq:fixedright}. Lemma~\ref{lem:right} therefore identifies the displayed assertion with a win for Builder in $\mathcal G$. Such a win gives an obstructing right cap at most $M-1$ by~\eqref{eq:rightcap}. Counting all round starts of the deterministic parity product in place of $Q$ gives an a priori bound. Since failure persists at larger right caps, binary search with~\eqref{eq:fixedright} and $L=(m+1)^{k_B}$ finds the least obstruction if desired.

For any proposed $n$, failure of $D_{H(n)}^m$ implies failure of $J_n^{m,L}$ by~\eqref{eq:sandwich}. We can now return to the \emph{base} game. Unfolding a finite-memory Builder win along directions yields a regular tree in the right sublevel. A left win at $n$ on that tree would give a successful word path against the displayed replies, a contradiction.

If Builder loses $\mathcal G$, then at every given $m$ with $L=(m+1)^{k_B}$ Inspector wins the complement in~\eqref{eq:fixedright}. Corollary~\ref{cor:conditional} supplies a bound $b$, and~\eqref{eq:sandwich} gives the answer $H(b)$. Writing $a(i)$ for the answer at $i$, a nondecreasing correction majorizing the identity is $\max\{m,\max_{i\le m}a(i)\}$. Testing both directions, with fresh padding for each right role, decides equivalence.
\end{proof}

\section{How large a correction is needed?}\label{sec:correction}

Colcombet~\cite[Section~11.5, pp.~189--190]{HDR} distinguishes domination from comparison up to polynomial loss and singles out the tree case. For distance automata on finite words, domination even implies an affine bound~\cite[Theorems~2--3]{CD}. Resets already allow higher degrees on a single branch, as we shall see.

For fixed $A,B$ with $f\preceq g$, let $\Delta(m)$ be the least $n$ satisfying $D_n^m$, with value zero on an empty right sublevel. In the opening example $\Delta(m)=2m+1$, witnessed by $a^{2m+1}b$ on the leftmost branch. In general, fixed-cap inclusion and the bound from Theorem~\ref{thm:compare} compute $\Delta(m)$ by binary search. It is nondecreasing but may be smaller than $m$, so the correction in the convention of~\cite[Section~2.1]{VB12} is $\max\{m,\Delta(m)\}$. The respective counter counts $k_A,k_B$ are unchanged by the checked and dual translations.

\begin{result}
For fixed automata with $f\preceq g$ there is an effective constant depending on the automata such that
\begin{equation}\label{eq:growth}
                    \Delta(m)\le 2^{O((m+1)^{k_B})}.
\end{equation}
With no right counters $\Delta$ is constant.
\end{result}

\subsection{From arbitrary copies to ordered vectors}

We first change the representation of the right tables in the \emph{base} game. An arbitrary copy is a memory state. Even with one idle counter and $m=0$, an occurrence can route copy~1 to copy~2 of the same state at the child. If the two copies there offer an even and an odd sink respectively, reading the zero vector as copy~1 misses the rejecting trace. A test on the original tables must follow the announced routes.

For the quantitative argument we may instead index the offers by the right state and the \emph{actual} capped vector. A trace begins at zero. Each occurrence determines the successor vector by its own operations, with overflow detected before the next lookup. There is no separate choice of successor copy. The two implications of~\eqref{eq:sandwich} remain valid for this new game. Indeed, if all traces succeed on all branches, following the entries indexed by the current vector implements a right strategy on the unfolded tree. Conversely, on a tree with $g(t)\le m$ a positional winning strategy in the capped product supplies the entry for each reachable state and vector at each node. No selected occurrence can overflow, and arbitrary legal offers complete the unreachable cells. In either direction the left tables and the direction histories are unchanged.

For these tables a private test for a violation needs only the right state, the vector and fixed control for overflow or odd parity, hence $O((m+1)^{k_B})$ states. General determinization would still cost a logarithmic factor in the exponent of~\eqref{eq:growth}. To remove it we change the game once more, ordering the vectors and allowing the opponent to lower them. The price is a change in the right cap in one implication.

\begin{samepage}
\begin{fact}[Ordered right histories]
Let $k=k_B>0$. There is a regular right guard $T'_m$ whose violation test uses a fixed number of chains of length at most $(m+1)^k$. For every state and letter, its successors in each chain form an initial segment. If $J'_n$ denotes the corresponding Inspector win for $\neg T'_m\lor W_n$, then
\begin{equation}\label{eq:relaxed}
 D_n^{g_k(m)}\ \Longrightarrow\ J'_n\ \Longrightarrow\ D_{H(n)}^m ,
 \qquad g_k(m)=(m+1)^k-1.
\end{equation}
\end{fact}
\end{samepage}
\begin{proof}
Here $g$ is the right tree cost, whereas $g_k$ is the numerical projection bound from Lemma~\ref{lem:projection}. On the prepared right automaton each table cell is now indexed by the right state, last-reset permutation and level vector of Section~\ref{sec:normal}. It specifies ticks on the idle choice step and an offer. A matching occurrence triggers its prescribed serial operations without further ticks, with overflow tested at every intermediate step. After a legal move the opponent may replace the resulting vector by \emph{any lexicographically smaller or equal vector} in $\{0,\ldots,m\}^k$, keeping the new state and permutation. Traces start in the initial order at zero. The guard requires safety and even parity on every such trace. The table includes cells even for unvisited vectors.

On a tree passing the guard on all branches, equality at each replacement yields a strategy in the ordered game. Lemma~\ref{lem:projection} projects it to a right win at $g_k(m)$, so $D_n^{g_k(m)}$ supplies the left strategy needed in the first half of~\eqref{eq:sandwich}.

Conversely, let a right strategy win at $m$ and simulate it without ticks in the ordered game. The invariant before a choice is $v\le_{\mathrm{lex}}w$ with equal permutations, where $v$ is the vector after replacement and $w$ the simulated vector. A lexicographic decrease can increase a later coordinate. For instance, at cap one, replacing $(1,0)$ by $(0,1)$ would make a compulsory $I_2$ overflow.

If $v=w$, no tick is needed. Otherwise at the first difference $j$ we have $v_j+1\le w_j\le m$. A single tick at $j$ clears the suffix, leaving a vector componentwise at most $w$. In the example it restores $(1,0)$. The simulated offer and any matching reply preserve the componentwise inequality throughout the forced chain. The next replacement restores the lexicographic invariant, and the two priority streams agree. Positional determinacy in this capped game on the tree now supplies a single table per node winning against all replacements. Together with the left refutation this gives the second implication.

A violation test guesses a matching trace. It accepts on overflow, or guesses an odd maximum and a cut, forbids greater priorities afterwards and requires the guessed priority infinitely often. A separate control bit records a successful visit. Each fixed control, state and permutation gives one chain ordered by the vector. The downward choice at the end of the round gives exactly initial segments of successors. Overflow uses a single accepting sink. The accepting set is a union of whole chains, and the initial set is a union of initial segments.
\end{proof}

The ordered guard changes the premise in~\eqref{eq:sandwich}. The two implications can now be compared directly, with $L\ge(m+1)^k$ in the first row.
\[
\begin{aligned}
 \text{Exact histories}\qquad &D_n^{\underline{m}} &&\Longrightarrow J_n^{m,L} &&\Longrightarrow D_{H(n)}^m,\\
 \text{Ordered histories}\qquad &D_n^{\underline{g_k(m)}} &&\Longrightarrow J'_n &&\Longrightarrow D_{H(n)}^m.
\end{aligned}
\]
Domination supplies the second premise at the larger cap $g_k(m)$. An implication given only at $m$ would not suffice. For example, take $m=1$, $k=2$, $n=0$, and two root letters: on one both machines idle, while on the other the left machine forces one increment and the right forces two successive increments of its initially second counter before idling, with all priorities even. On the second root the true costs are $1$ and $2$, so $D_0^{\underline{1}}$ holds, yet the ordered guard passes at cap~$1$ via $(0,0)\to(0,1)\xrightarrow{\text{tick}}(1,0)\xrightarrow{I_2}(1,1)$ (and every permitted downward replacement after the first increment still allows this repair), letting Builder choose that root despite $D_0$ failing. The benefit of this extra latitude appears in determinization. With $s$ states, unrestricted ordered trees can require $O(s\log(s+1))$ bits to record state locations. For a fixed number of chains we can recover all locations from interval lengths in $O(s)$ bits.

\begin{samepage}
\begin{fact}[Counting ordered trees]
Suppose a nondeterministic B\"uchi test on $s$ states is partitioned into a fixed number of chains. In each chain the initial states and the successors of each state on each letter are initial segments. The accepting set is a union of chains. An equivalent deterministic test with a Rabin condition on transitions has $2^{O(s)}$ states.
\end{fact}
\end{samepage}
\begin{proof}
The key to the count is that the ordered trees of Appendix~\ref{app:games} need no names here. We identify nodes by their addresses as in history trees~\cite{Schewe}. After each update the root label is an initial segment on each chain. The children of a node occupy consecutive intervals, oldest first, covering a prefix of the parent's interval on that chain. Indeed, before pruning, successor sets are unions of initial segments, and each new accepting child takes a whole such segment or nothing. Deletion of states already in older siblings removes a prefix, also from all descendants. Within the remaining interval the same argument applies recursively. Clearing descendants leaves the property intact.

Thus the ordered shape and the counts of private states at each node on each chain determine the tree. In postorder these private parts occur in chain order, followed by absent states. For $t\le s$ nodes the shape needs at most $2t$ parentheses. The private counts and the absent count on a chain of length $l$ give $\binom{l+t}{t}$ possibilities. With $c$ fixed chains of lengths $l_1,\ldots,l_c$, the total, including the empty sink, is at most
\[
 1+\sum_{t=1}^s 4^t\prod_{i=1}^c\binom{l_i+t}{t}
 \ \le\ 1+s\,4^s 2^{s+cs}=2^{O(s)} .
\]

An address is a sequence of child indices. Its bad event occurs unless the same node survives the update at that address, so immediate reuse of a vacated address counts as bad. Its good event occurs when the surviving node there turns green. A Rabin pair for each address requires finitely many bad and infinitely many good events at some address. This detects exactly a permanent node turning green infinitely often. A permanent node eventually has a fixed address since new siblings are appended on the right and only finitely many older siblings can disappear at each ancestor. Conversely an address with no further bad event tracks one node. Both events can be read from a transition, so the state needs neither names nor the previous event set. The run argument of Appendix~\ref{app:games} now applies.
\end{proof}

\begin{proof}[Proof of the quantitative bound]
For $k=k_B>0$, domination gives $D_n^{g_k(m)}$ for some $n$. By~\eqref{eq:relaxed} and Corollary~\ref{cor:conditional}, Inspector wins $\Fair\land(\neg T'_m\lor\Cut)$. A nondeterministic B\"uchi test guesses which of $\Fair\land\Cut$ and $\Fair\land\neg T'_m$ holds. The first uses only fixed public control. In the second, a bit alternates between waiting for a visit in the public fairness test and one in the violation test. The public modes and visit bits split each chain into fixed copies, with singleton chains for public-only states. Since the public updates depend only on the public letter and finite modes, successors remain initial segments and acceptance is by whole chains. There are $s=O((m+1)^k)$ states.

The deterministic Rabin test may have exponentially many pairs, but Inspector seeks the Rabin condition and therefore has a positional win in the product by Appendix~\ref{app:games}. The pairs add no strategy memory. Only fixed public control and the ordered tree survive a round, so $Q_0\le 2^{O((m+1)^k)}$. For fixed left data the bound of Section~\ref{sec:extract} is linear in $Q_0$ and requires only the finite strategy graph and unconditional fairness. The second implication of~\eqref{eq:relaxed} costs another polynomial, since $F$ is affine in the cap and $H$ has degree $k_A$ for $k_A>0$. Thus~\eqref{eq:growth} holds for $k>0$, while all right sublevels coincide for $k=0$. We have no matching lower bound for this general estimate.
\end{proof}

\subsection{Polynomial corrections}

If the right trace is unique on each branch, we can dispense with the determinization responsible for the exponential in~\eqref{eq:growth}.
For a nondeterministic all-values B automaton on the right we can use the exact vector test without padding replies. Each offer already has exactly one reply per direction, so every branch has a unique right trace. The actual state and vector index the offer directly. A deterministic monitor stores just these data and a permanent overflow flag, emitting the right priority on each round. A fixed parity monitor combines these outputs with the public tests. Thus $Q_0=O((m+1)^{k_B})$. Since~\eqref{eq:number} is linear in $Q_0$ for fixed left data and $H$ has degree $k_A$ for $k_A>0$,
\[
              \Delta(m)=O\bigl((m+1)^{k_A k_B}\bigr).
\]
For $k_A=0$ a finite left cost is zero. The same argument works for a nondeterministic checked B automaton on the right, since the extra accounting choices are Runner's and the subdivisions have a single direction.

\begin{example}[Every positive degree occurs]
We generalize the two-letter example of~\cite[Example~2.1]{VB12}. For each $r\ge1$ the two machines read only the leftmost branch up to its first delimiter. On $a_i$, $1\le i\le r$, the right machine increments coordinate $i$ and resets all coordinates with larger indices. Earlier coordinates idle. The left machine counts letters with one counter. Both machines reject an endless wait and accept idly after the delimiter or on leaving the branch. A right cap $m$ permits at most $(m+1)^r-1$ letters before the delimiter, since the vector increases strictly in lexicographic order. For $m>0$ counting in base $m+1$ realizes every step up to the all-$m$ vector, and for $m=0$ the delimiter can come first. Thus $\Delta(m)=(m+1)^r-1$ even for two deterministic machines. This attains the exponent $k_A k_B$ for every $k_B=r$ when $k_A=1$.
\end{example}

The proof of Vanden Boom~\cite[Lemmas~4.33--4.34 and Property~4.36, pp.~104--108]{VB12} already yields $O((m+1)^{k_B})$ for the more restricted pair of nondeterministic S on the left and nondeterministic B on the right, with the simple actions used there. To see the degree, suppose domination holds and consider Adam's finite-memory win in the auxiliary Muller game restricted to Eve's $F$-winning region. If the right sublevel is empty, the claim is vacuous. Otherwise a pair of runs with right cost at most $m$ forces $F$ against every choice of direction and of the left transducer, so every reachable prefix remains in Eve's $F$-winning region and the induced play is legal in the restricted game, retaining the right actions and bounding the original S value of the chosen left run from above by the transformed left cost. The transformed left parity must hold, since right parity holds and all right counts are bounded.

On any stretch without a reset of one transformed left counter, two increments of that counter cannot start with the same game position, memory and right vector. Otherwise Property~4.36 forces a right increment without a reset of its coordinate between equal vectors. Counting these triples gives the bound. For an arbitrary alternating left automaton, a single run chosen together with the right run need no longer describe all the obligations.

\subsection{When a fixed number of right copies suffices}

Nondeterminism is one way to avoid storing all right histories. For alternating machines we can also do so if those histories can be grouped into a fixed number of copies at a polynomial cost.
Suppose that on every tree with $g(t)\le m$ Runner can win on the right using $L$ copies per node and state at cap $P(m)$ for a fixed nonnegative integer-valued polynomial $P$. Here $L\ge1$ and $P$ are uniform over $m$ and trees. We can now play the fixed-copy table game of Section~\ref{sec:comparison} with this $L$, dropping the earlier size restriction. The table may vary with the node, the tree and $m$. Within a cell, all histories have the same offer and the same route for each occurrence, whether or not their vectors agree. Since the padding replies require only an idle sink, we can include them in the tables. The argument for~\eqref{eq:sandwich} now yields
\[
              D_n^{P(m)}\ \Longrightarrow\ J_n^{P(m),L}\
                    \Longrightarrow\ D_{H(n)}^m .
\]
The first implication uses any successful right table. The second uses the assumed representation only on trees of right cost at most $m$.

For every right state and copy the guard records reachability and the maximum of each coordinate separately. Each matching occurrence acts on these maxima, and its target takes the maxima of all incoming values, with any overflow recorded permanently. This is exact because each update acts monotonically on its own coordinate and occurrences are available independently of the vector. Padding extends every finite trace. The maxima can come from different traces. For instance the two histories in the three-counter example give the joint vector $(1,1,0)$, which neither attains. The argument depends on the offer and routing in each cell being independent of the numerical vector.

With $L$ fixed, universal trace parity has a fixed deterministic monitor. For $N=|Q_B|L$ after preparation we therefore have $Q_0=O((P(m)+1)^{k_B N})$. Domination supplies the premise of the first implication for some $n$. Extraction followed by the second implication yields $\Delta(m)=O((P(m)+1)^{k_A k_B N})$.

The first application has $L=1$ and $P(m)=k_Bm$. For a reset-free all-values B automaton, cap $m$ allows at most $k_Bm$ increments in total (compare~\cite[Theorem~4.9(a)]{VB12}). A simultaneous positional strategy in the fixed-tree game with this decreasing budget supplies an offer for the least winning remaining budget at each winning position. Each successor's least budget is at most the current one minus the number of increments. On an infinite play these budgets eventually stabilize and the tail follows the positional strategy. Thus a single copy suffices at cap $k_Bm$.

The second application uses visits to a B\"uchi set to synchronize histories. For alternating B-B\"uchi, the bounded-memory approach goes back to Vanden Boom~\cite[Theorems~4.9(c) and~4.28]{VB12}. Fijalkow et al.~\cite[Theorem~1]{FHKS} give $2(k_B!)$ memory states with polynomial loss on chronological arenas. We prove the condition directly on our trees with $L=2(k_B!)$ and $P(m)=(m+1)^{k_B}-1$ for independent all-values counters.

Genuine B\"uchi visits carry priority~2 and other original moves priority~1. A successful sink continues to visit, and subdivision moves of priority zero never count as visits. For a winning strategy at $m$ we can partition the depths into successive finite intervals so that every compatible play sees a visit in each interval. Indeed, from any starting depth arbitrarily long delays would yield an infinite delay by finite branching. A copy stores the last-reset order and one bit for a visit in the current interval. The interval boundaries belong to the node-dependent tables.

At each reached node, state, order and bit we choose a history of the original strategy with lexicographically greatest ordered vector, computed as in Section~\ref{sec:normal} without ticks. Its offer leads, for every reply, to a represented cell. At the end of an interval its visit test succeeds before the bit is cleared.

The tick argument for ordered histories now bounds the cost. A private simulation maintains a vector lexicographically at most the representative's. At equality it needs no tick. Otherwise a tick on the idle choice step at the first differing coordinate is legal at $m$ and clears the suffix, leaving a vector componentwise at most the representative's. Monotonicity preserves that inequality through the forced chain for the chosen reply. The representative may change at the child, restoring the lexicographic invariant. These ticks occur only in the proof. Projection bounds the actual cost by $(m+1)^{k_B}-1$. For checked B, a rejecting sink for a failed check preserves the B\"uchi condition, and the copy count applies per state of the translated machine. The finite intervals of guaranteed visits are what allow the representatives to change without losing acceptance.

\begin{observation}[Other regular fairness assumptions]
For a general public regular condition $F$ with the same independence of the reaction menu, a history might have no fair extension. In the replacement argument give Builder a bit at each round start and let $P_\infty$ mean that \emph{all} bits are 1. A deterministic flag records the first zero permanently. The trace and public conditions become, respectively,
\[
 (P_\infty\Longrightarrow\mathsf{Streett}_B)\land(F\Longrightarrow E)
 \quad\text{and}\quad F\Longrightarrow(P_\infty\land\neg\Cut)
\]
with the monitor and copy count recomputed accordingly. In the forward proof Builder marks a node 1 exactly when some continuation under the original strategy satisfies $F$. No descendant of a zero is marked. Each prefix of an all-one path therefore has a fair extension, possibly different for each prefix, so the prefix bound applies.

Conversely, if the start announces zero, there is no fair outcome and cap zero suffices. Otherwise we restrict the product to vertices reachable along paths announcing 1 throughout, including at the start. A positive closed walk in this restricted product after deleting a coordinate's resets would violate the first implication on an all-one path. The bound between resets applies to all such finite paths. By the public condition these include every prefix of every fair outcome. Builder can hide the bit by internal simulation. Increment cycles may persist in regions with no fair continuation.
\end{observation}

\begin{samepage}
\section{When do the levels stabilize?}\label{sec:stabilization}

For comparison, a single right sublevel must contain all the counterexamples. For stabilization, the relevant set is instead the union of the levels. We will test this union by its behaviour on regular trees.

Let $R$ be a given regular language of input trees, possibly all trees. A \emph{regular tree} unfolds from a finite rooted graph with one label and two named successors per vertex. A regular language, recognized by a parity tree automaton, may also contain trees with no such presentation.

\begin{theorem}[Relative eventual constancy]\label{thm:stabilize}
For an alternating all-values B, checked B or dual S automaton, it is decidable whether there is an $N$ such that
\[
             R\cap L_m=R\cap L_N\qquad(m\ge N),
\]
where $L_m$ is the sublevel at $m$. On success one can compute the least such $N$ and a parity tree automaton for the common language. On failure, for every proposed cutoff one can compute a regular tree in $R$ of finite value above that cutoff. The same decision, least cutoff and limit construction apply to the complementary S superlevels relative to $R$.
\end{theorem}
\end{samepage}

\subsection{Which witnesses can be replaced?}

Every nonempty regular tree language has an effectively computable regular witness. As in Section~\ref{sec:arena}, an announcer supplies a letter and one offer per state, a challenger chooses a direction, and a private word test looks for a matching odd play from the initial state. Winning means that no such play exists. Positional offers on an accepted tree suffice, and conversely the announcements unfold along directions to \emph{one} tree shared by all plays. Appendix~\ref{app:games} yields a finite-memory winning strategy on success, hence a regular witness.

Duality with a parity flip gives complementation. Initial choices by the appropriate player give union and intersection, hence tests for difference, inclusion and equality. At fixed caps, finite control stores the bounded or saturated vector and executes each ordered instruction list, retaining intermediate violations and the maximum priority.

The finite domain $D_{\mathrm{fin}}=\bigcup_n L_n$ of an all-values B automaton need not itself be regular. Erasing the numerical counters but retaining the action labels gives a candidate regular superset. Let $Q_{\mathrm{env}}$ consist of trees on which Runner can force
\begin{equation}\label{eq:env}
   \Even \ \land\
     \bigwedge_{j=1}^k
       \bigl(\operatorname{Inf}(\mathrm{inc}_j)
              \Longrightarrow\operatorname{Inf}(\mathrm{reset}_j)\bigr).
\end{equation}
A finite monitor reading the instructions in order recognizes this condition (Appendix~\ref{app:games}), so $Q_{\mathrm{env}}$ is effectively regular.

\begin{lemma}\label{lem:envelope}
The least regular language containing $D_{\mathrm{fin}}$ is $Q_{\mathrm{env}}$. These two sets agree on every regular tree.
\end{lemma}
\begin{proof}
Every bounded play satisfies the implications in~\eqref{eq:env}, so $D_{\mathrm{fin}}\subseteq Q_{\mathrm{env}}$. For a regular tree in $Q_{\mathrm{env}}$, histories on its finite presentation correspond exactly to histories on the unfolding provided we retain directions and occurrences even at coincident successors. Resolving Runner's choices by a finite-memory winning strategy, including the objective monitor, leaves a finite graph in which we keep every intermediate instruction position. A reachable closed walk with an increment but no reset of that coordinate could be repeated in violation of~\eqref{eq:env}. The bound between resets from Section~\ref{sec:remove-right} therefore applies simultaneously to every play, placing the tree in $D_{\mathrm{fin}}$.

If a regular language $C$ containing $D_{\mathrm{fin}}$ missed part of $Q_{\mathrm{env}}$, the difference $Q_{\mathrm{env}}\mathbin{\backslash} C$ would contain a regular tree. Agreement on that tree gives a contradiction.
\end{proof}

To see that containment can be strict, consider the automaton that forces both directions with even priority, increments on $a$ and resets on $b$. The successive levels of a tree carry the letters of
\[
                     ab\,a^2b\,a^3b\,a^4b\cdots .
\]
As in Colcombet's growing-block example~\cite[Remark~2.9]{HDR}, every branch satisfies~\eqref{eq:env} but the cost is infinite.

\begin{observation}[The envelope and individual sublevels]
Replacing every right sublevel in~\eqref{eq:preorder} by the envelope would require a uniform left bound on the entire finite domain. This fails even for $f=g$ equal to the waiting cost, although domination then holds with $n=m$.
\end{observation}

\subsection{An exact test at each candidate cutoff}

A proposed cutoff can fail only if some tree of finite cost is missing at that level. Although the finite domain need not be regular, the difference between the envelope and the proposed level is regular. If nonempty under the restriction, this difference contains a regular tree, on which Lemma~\ref{lem:envelope} guarantees finite cost.

\begin{proof}[Proof of Theorem~\ref{thm:stabilize}]
For an all-values B automaton and each $N$ we claim that
\begin{equation}\label{eq:cutoff}
 \bigl(\forall m\ge N\quad R\cap L_m=R\cap L_N\bigr)
       \quad\Longleftrightarrow\quad R\cap Q_{\mathrm{env}}\subseteq L_N .
\end{equation}
By monotonicity the left side says $D_{\mathrm{fin}}\subseteq\overline R\cup L_N$. Since the superset is regular, Lemma~\ref{lem:envelope} allows us to substitute $Q_{\mathrm{env}}$ for $D_{\mathrm{fin}}$ in this inclusion. A regular witness in $(R\cap Q_{\mathrm{env}})\mathbin{\backslash} L_N$ has finite cost above $N$, and successive capped tests on its presentation find its value.

The initial union of the original automaton with the counter-free test of $\overline{R\cap Q_{\mathrm{env}}}$, using idle operations for unused counters, has level $L_n\cup\overline{R\cap Q_{\mathrm{env}}}$ at $n$. Universality of this level is exactly the inclusion in~\eqref{eq:cutoff}. Theorem~\ref{thm:main} therefore decides existence of a cutoff and supplies an upper bound on success. Binary search from zero using~\eqref{eq:cutoff} gives the least $N$, and $R\cap Q_{\mathrm{env}}=R\cap L_N$ gives the required limit automaton. This includes the empty finite domain.

The translations in Section~\ref{sec:variants} preserve every sublevel, so the least cutoff is unchanged for checked B and dual S. Complementation within $R$ gives the same cutoff for $\{S>n\}$ and its relative limit. For $\{S\ge n\}$ the positive indices shift by one, so minimization also tests level zero, which contains every tree.
\end{proof}

The finite-tree support argument of~\cite[Remark~2 and Theorem~2]{CLCSL} and the boundedness identity in~\cite[Remark~2.2]{VB12} motivate this reduction. Here the witness argument concerns a difference of two regular languages. A failed universality test may instead have only infinite-cost counterexamples. The simultaneous response theorem of Section~\ref{sec:width} remains a statement on arbitrary trees, including those with transfinite ranks.

Returning to the waiting cost $f$, let $R$ exclude trees whose leftmost branch begins with $aaa$. Since at most two $a$'s can precede the first $b$, we have $R\cap L_2=R$. The prefix $aab$ witnesses $R\cap L_1\ne R$, so the least cutoff is two. If we retain only the mode that waits for $b$, a missing $b$ gives infinity and the unrestricted levels still never stabilize. Requiring in addition an initial $a$ and a $b$ by depth two gives a proper regular limit with the same least cutoff two.

\section{Complexity of the decision procedures}\label{sec:size}

There are two distinct sources of growth. A public game may contain all the tables even though a private test follows just one trace through them. A numerical bound produced by the game may itself be so large that expanding the counters up to that bound costs a further exponential.

\begin{result}
On explicit one-way descriptions the decisions in Theorems~\ref{thm:main}, \ref{thm:compare} and~\ref{thm:stabilize} take at most triply exponential time. The same upper bound gives a sufficient cap on success, with the right cap supplied in binary for comparison, or an obstructing right cap on failure of comparison. The limit automaton and regular witnesses at a supplied binary cap can also be obtained within this time, using the computed obstruction in the comparison case. Four exponentials suffice for minimization and witnesses at the least obstruction.
\end{result}

We count bit operations. Let $l$ include the explicit alphabets, states, transition formulas, instruction lists and any regular restriction or numerical input. The level $E_0$ consists of polynomial bounds in $l$, and $E_{i+1}$ of bounds $2^b$ with $b$ at level $E_i$. For $i\ge1$ raising a quantity at $E_i$ to a power at $E_{i-1}$ stays within $E_i$, as is seen by taking logarithms. The following dependencies explain where the extra exponentials enter.

\begin{center}
\small
\begin{tabular}{@{}p{.36\linewidth}cp{.45\linewidth}@{}}
\toprule
Object & Bound & Source of the bound\\
\midrule
Local control, left copies and private word states & $E_1$ & Orders, accounting bits and priority registers\\ \addlinespace[3pt]
Profile monoid and left tables & $E_2$ & Sets of profiles and choices per cell\\ \addlinespace[3pt]
$\Cut$ test and one right trace & $E_2$ & A few matrices or one delayed copy with its monitor\\ \addlinespace[3pt]
Full decision game & $E_3$ & Separate determinization of public tests and trace violations\\ \addlinespace[3pt]
Minimization and witnesses at the least obstruction & $E_4$ & Explicit vectors at computed caps and the resulting games\\
\bottomrule
\end{tabular}
\end{center}

\subsection{From local choices to the public game}
Removing unused counters and compressing priorities while preserving order and parity gives $k,d=O(l)$. On the padded unary subdivisions we distribute the formulas only after any dualization. There are at most singly exponentially many control types, including accounting bits, pending instructions, orders and up to $k$ priority registers. At a fixed type the original formula or its dual has polynomial length before distribution, and each accounting choice is local to one subdivision step. Thus explicit offers, occurrences and all bundle bounds $V$ lie at $E_1$.

The envelope for stabilization permutes only $O(l)$ events (priorities, increments, resets and a dummy). Its control is at $E_1$ and its priorities at $E_0$. The monitor updates along the instructions, with the maximum priority retained over the finite expansion. The union with the complementary regular test uses disjoint controls after the initial choice, preserving these bounds.

By the position count in Section~\ref{sec:parameters}, $O(k(d+1))$ multiplications by factors at $E_1$ suffice for the copy count and the coefficients of the affine cap map before applying $g_k$. Thus $K$ and the number $s$ of left word states are at $E_1$. There are at most $E_2$ left tables. They can be indexed by strings of length at $E_1$, and the private test consults a cell on the current round without storing the table.

With $\ell$ counters the profile monoid has size $z\le 2^{s^2(d+2)3^\ell}$, at level $E_2$. Multiplication, sharpening on idempotents and ideal comparisons use polynomially many scans of these finite data per entry. Each test in~\eqref{eq:lists} needs $O(z)$ nondeterministic states before taking subsets. There are at most $z^3$ triples and $z$ stages. Hence the joint control is at $E_3$.

The $\Cut$ test need only read the reports of a round. A round visits each stage at most once, and its choices and reports use $\mathrm{poly}(z+s)$ bits. Storing a stage, a finite phase, an endpoint and a constant number of matrices costs $E_2$ states, so no determinization of the joint control occurs here. The last recurrent stage gives $\Fair$ with $O(z)$ priorities.

\subsection{Keeping the right monitor small}
The public fairness test can have many more priorities than the right automaton. Permuting all of them could add an exponential before the private trace test. We permute only the $a=O(l+1)$ events for right priorities, increments, resets and a dummy. Each round begins with the dummy carrying the public priority, followed by the other events of the round in fixed order with public priority zero. For each position $j$ of the most-recent-first permutation, an accumulator, initially zero, records the maximum public priority since the last visit to $j$. Each event contributes its priority to all accumulators. For an event in position $j$, the monitor reads the maximum $b$ there, clears only that accumulator and moves the event to the front.

Let $U$ be the set of the first $j$ events in the permutation. The predicate $E(U)$ holds when $U$ contains a right priority and the largest such priority is even. It is false when there is none, covering the first dummy event. Each pair $(j,b)$ has an even and an odd output priority, in disjoint ranges increasing lexicographically with the pair. The output is even precisely when~\eqref{eq:trace} holds with recurrence given by membership in $U$, right parity given by $E(U)$ and public fairness given by evenness of $b$.

If $r$ events recur, eventually no position larger than $r$ is visited and position $r$ is visited infinitely often with exactly the recurring set. That set contains a right priority because every round supplies one. The intervals between successive visits to $r$, open on the left and closed on the right, partition a tail. Since their largest recurring maximum is the largest recurring public priority, the largest recurring pair determines the correct parity. Taking the maximum output within each round preserves this parity. The permutation and accumulators give
\[
 h\le a!\,(2p+1)^a,\qquad h'=1+h|D|,
\]
where $p\le z$ is the stage count and $D$ is the right letter alphabet of Section~\ref{sec:remove-right}. Both sizes and the number of priorities are at $E_2$. Consequently right tables use at most $E_2$ bits each, and a guessed violating trace uses at most $E_2$ states, including the delayed copy, monitor and parity guess.

\subsection{Solving the game and producing witnesses}
The public tests and existential trace tests can be determinized separately. For a B\"uchi test of size $r'$ the named trees of Appendix~\ref{app:games} have $2^{O(r'\log(r'+1))}$ possibilities. The ordered shape with names and the deepest node containing each state, or its absence, determine the tree. To combine the Boolean conditions, it suffices to permute the $O(r')$ deletion and green events together with any remaining priority events and a dummy, using the within-round convention above. For a fixed number of tests of size at $E_2$ this gives $E_3$ states and $E_2$ priorities. Enumerating complete rounds, intermediate choices and transitions fits $E_3$. For a supplied binary $m$ the same holds for the exact capped right game since $(m+1)^{k_B}$ is at $E_1$.

A parity game on $v$ vertices with $d'+1$ priorities can be solved in time polynomial in $v(v+1)^{d'+1}$ and its explicit edges. For each odd priority a counter records its visits since the last larger priority, losing on exceeding $v$. A positional even win respects these counts, since a repeated vertex of that priority in such an interval would give a repeatable losing cycle. Conversely every safe play has even recurring maximum. Attractor deletion solves the resulting safety game, with edge priorities first placed on intermediate vertices if needed. This accounting, also used in~\cite[Section~7.4]{PW}, keeps the game and strategy at $E_3$, with a parity flip if necessary for the other player.

With $Q_0$ at $E_3$ and $p\le z$ at $E_2$, equations~\eqref{eq:ci}--\eqref{eq:number} and the final application of $H$ give numerical bounds at $E_3$. The same holds for~\eqref{eq:rightcap}. In the stabilization problem the intersection of the envelope with $R$ supplies the limit on success. For a proposed binary cap, failure of universality or of~\eqref{eq:cutoff} gives a regular witness by the difference game of Section~\ref{sec:stabilization}. The capped automaton has size at $E_1$, so this construction also fits $E_3$.

For failed comparison, expanding the right vectors at the computed obstruction could cost another exponential, since the obstruction itself can be at $E_3$. Instead we fix the winning Builder strategy in $\mathcal G$. For a proposed binary left cap $n$, the retention policy of Section~\ref{sec:word} supplies Inspector's summary moves with deterministic tie-breaking. Its parameter $R=\max\{3,s(n+1)^\ell\}$ is at $E_1$. By the cut count a retained unstable list in class $J$ has at most $d(J)R+1$ entries. All such lists together use at most $E_2$ bits, while stable stages need only finite product data. Even enumerating the cuts for a shortening fits $E_3$ time per update.

Only the directions remain free, so the graph, of size at most $E_3$, unfolds to a single regular tree. Every outcome is fair. The right tables therefore win at the computed cap. A left win at $n$ would give $W_n$ on some outcome by tracing the strategy against the left tables. Coverage and fairness would then give $\Cut$, contradicting Builder's win. The finite presentation can contract the forced subdivision levels.

\subsection{The cost of minimization}

Minimizing the failing right cap requires a new test of~\eqref{eq:fixedright} at each candidate in the binary search up to the computed bound. Its vectors and copies are at $E_3$, its explicit tables and determinized game at $E_4$, and its priorities at $E_3$. For ordinary fixed-cap inclusion at such caps the counter product has at most $E_3$ states. The regular witness game likewise needs at most $E_4$ vertices and $E_3$ priorities, since its private path test stores only an automaton state and a parity guess. Enumerating edges, solving, unfolding finite memory to a finite presentation and binary search all fit $E_4$. Each test starts with the original inputs, so consecutive tests do not compound the determinization cost. The time estimates are analytic (Appendix~\ref{app:checks}). We have no matching lower bound.

\subsection{Other presentations}

The exact levels and the boundedness preorder play different roles in two extensions of these decisions.

\begin{observation}[One-sided reports]
Finite positive Boolean combinations of sublevel languages follow by union and intersection after translation. Within a \emph{single} strategy, suppose a regular objective sees the usual move data and a bit $[z\le n]$ at each report. If changing any set of zero bits to ones on the same infinite play preserves acceptance, a deterministic monitor can use the accounting bits at reports. Stopping at the first excess realizes the exact bits. Conversely every one produced in a capped accounting play is correct, so the true sequence can only increase these bits. This reduces the test to all-values B. For a downward closed objective we first exchange players and complement the objective, then complement the resulting levels.
\end{observation}

\begin{observation}[Two-way presentations]
For the two-way B-parity model of~\cite[Theorem~6]{BCKPV}, the effective translation to one-way alternating B-parity gives mutual correction functions uniform over trees. They preserve the finite domain pointwise and boundedness on every subset, which suffices for the domination and stabilization decisions. Individual levels may change.

For stabilization on $R$ we can also recover the original least cutoff. Each original capped test is effectively regular. Viewed as a two-way cost test with idle counters, it takes only the values zero and infinity. The finite values of its translation have a common bound given by the correction of zero. Its finite domain is therefore one regular level and equals its computable envelope by Lemma~\ref{lem:envelope}, even without knowing the bound. On a positive instance we intersect $R$ with the envelope of the translated \emph{original automaton} and test inclusion in successive original capped languages. Equality of finite domains and~\eqref{eq:cutoff} identify the first success with the least cutoff. This argument requires no equality of numerical costs under the translation.
\end{observation}

\section{A shared threshold with opposite inequalities}\label{sec:mixed}

How much can one extra increment change? On a leftmost branch beginning with $a^x b$, two machines count $x$ on both coordinates, then nondeterministically pad both by $k\ge0$ on the remaining input. They must eventually finish and reject if the delimiter never appears. The first reports $(x+k,x+k)$ and the second reports $(x+k,x+k+1)$. For a B budget $m\ge x$ their largest S reports are $m$ and $m+1$ respectively. Below $x$ neither has a feasible run. Both B minima are $x$ and both unrestricted S suprema are infinite.

In Theorem~\ref{thm:compare} fixing the right budget left us free to increase the left bound. Here at level $n$ we ask a single strategy to force even parity and, on \emph{each} play,
\[
    \text{every B report is at most }n
       \qquad\text{and}\qquad
    \text{every S report is strictly greater than }n .
\]
The first machine accepts nothing at any level. The second accepts exactly those prefixes with $x\le n$, by choosing $k=n-x$. Only the first family stabilizes, although the relative values agree up to a unit correction.

Let $M_n$ denote the language at level $n$. Reports are non-destructive, empty lists impose no condition, and updates and reports within a move occur in order. Reports never affect the available transitions. The languages need not increase with $n$. Kuperberg and Vanden Boom~\cite[Section~3, Theorem~4]{KV} translate BS-automata to a hierarchy up to BS-equivalence. In~\cite[Section~3.4, Theorem~3.17]{VB12}, maximizing S over runs satisfying a given B budget allows corrections to both the budget and the resulting S values. The example shows why such corrections cannot decide our question. The infinite sequences of bounded and strongly unbounded gaps of~\cite[Section~3]{BC} impose different conditions as well.

A pair consists of one B and one S counter. A joint reset clears both at the same point of the instruction list. In the table, increasingness is a promise, and a supplied union is promised correct. Except in the open case of independent resets with unknown union, the last column gives completeness under computable many-one reductions.

\begin{center}
\small
\begin{tabular}{@{}lp{.47\linewidth}l@{}}
\toprule
Automaton & Question and assumptions & Complexity\\
\midrule
Alternating, 1 pair & \raggedright Stabilization, increasing, no resets & $\Sigma^0_2$\\
\midrule
Nondeterministic, 1 pair & \raggedright Uniform universality, even for increasing families with union all trees & $\Sigma^0_1$\\ \addlinespace[4pt]
 & \raggedright Stabilization, increasing, with a supplied regular union & $\Sigma^0_1$\\ \addlinespace[4pt]
 & \raggedright Stabilization, increasing, with joint resets only & $\Sigma^0_1$\\ \addlinespace[4pt]
 & \raggedright Stabilization with no monotonicity promise, even without resets & $\Sigma^0_2$\\ \addlinespace[4pt]
 & \raggedright Stabilization, increasing, independent resets, unknown union & Undecidable, in $\Sigma^0_2$\\
\midrule
Nondeterministic, 2 pairs & \raggedright Stabilization, increasing, with reachability on one branch & $\Sigma^0_2$\\
\bottomrule
\end{tabular}
\end{center}

All one-pair lower bounds use no resets and at most one report per coordinate per play. In the supplied-union case the reduction fixes a single proper regular language. The reductions also work when all B values count or when S reports reset their counter, since no reported S value is reused. With mandatory check-reset the one-pair constructions need no separate reset before the final report.

At a fixed threshold, saturation at $n+1$ commutes with increment, idle and reset up to saturation and preserves every report test, including those before a reset in the same move. The fixed-level equality test of Section~\ref{sec:stabilization} thus makes
\[
 \exists N\ \forall m\quad (m<N\ \lor\ M_m=M_N),
\]
a $\Sigma^0_2$ condition. Requiring $M_i\subseteq M_{i+1}$ for every $i$ adds a $\Pi^0_1$ condition and leaves this upper bound unchanged. Uniform universality $\exists n\ (M_n=T_\Sigma)$ is in $\Sigma^0_1$. For an increasing family with a given regular union, stabilization similarly asks whether one level equals that union. When increasingness is a promise, the corresponding reductions satisfy it on both positive and negative instances. Appendix~\ref{app:codes} gives the coding of the finite descriptions.

\subsection{Comparing two finite counts}

The common padding in the opening example implements a comparison of two arbitrary finite counts. Suppose a run has collected $x$ on B and $y$ on S. On the infinite suffix of the leftmost branch, Runner may take any finite number $k$ of simultaneous increments, then report both values and enter an accepting idle sink. One variant adds an extra S increment just before reporting. The loop has odd priority, so perpetual waiting loses regardless of the suffix letters. With $\epsilon=0$ or $1$, respectively, success means
\begin{equation}\label{eq:padding}
  \exists k\ge0\quad x+k\le n<y+k+\epsilon
  \quad\Longleftrightarrow\quad x\le n\ \land\ x<y+\epsilon .
\end{equation}
Subtraction gives necessity, and $k=n-x$ suffices for the converse. Thus $\epsilon=0$ tests strict inequality and $\epsilon=1$ tests weak inequality, with least cap $x$ when the comparison holds and $\infty$ otherwise. In particular $y$ can be arbitrarily large even at a small cap. The number $n-x$ describes a strategy choice, so the moves remain unguarded.

Each comparison uses only one collection of the two counts and one pair of final reports. It can ignore all earlier and later input except the two selected blocks. For example, equality of two separated unary blocks is enforced by a universal choice of the two weak orientations \emph{before reading either block}, with independent choices of $k$ afterwards. A nondeterministic choice of the two strict orientations instead detects a mismatch. These are one-way constructions. The infinite suffix supplies room for padding even when the displayed blocks are short.

\subsection{Event programs and computation traces}\label{sec:source}

A finite deterministic program acts on nonnegative registers initially zero. Each instruction increments a register, or jumps on zero and otherwise decrements and jumps. A control location can mark an event, and halt has no successor. We shall use two problems about the unique computation, halting and visiting event locations only finitely often.

The standard two-stack simulation of a Turing tape keeps the scanned symbol in finite control. Each stack is a register of nonzero digits in a fixed base, with top digit least significant and zero denoting the empty stack. A push multiplies by the base and adds the digit, transferring units to an empty scratch register at one base per unit and then transferring back. A pop transfers one unit to scratch per complete base group, remembers the remainder in finite control and restores the quotient. An empty pop returns a blank. A tape move pushes the written symbol on one side and pops the other. An extra zero register implements unconditional jumps. Repeated decrements can write an input integer in unary on a stack, and a dedicated event location can be visited once per output. This yields the usual $\Sigma^0_1$-completeness of halting from zero.

Having only finitely many event visits is a $\Sigma^0_2$ condition since it asserts that after some time no event occurs. For hardness, consider a predicate $\exists u\,\forall v\,P(e,u,v)$ with decidable $P$. At stage $s$ the program computes the least $u\le s$ passing all tests $v\le s$, using $s+1$ if none passes. It signals once when this answer differs from the previous one, with any fixed initialization. A least true witness eventually stays the answer. In its absence every finite set of candidates is eventually eliminated, so the answer changes infinitely often. Each stage terminates, giving $\Sigma^0_2$-hardness even for computations continuing forever.

\subsubsection{What a finite scanner can check}

A tree will display a finite prefix of the computation, leaving only the numerical consistency of two consecutive records for the counters to check.

A trace of $m$ instructions has $m+1$ records followed by a terminator. Each record starts with a descriptor naming its control location and outgoing instruction, including the selected branch of a conditional. Exactly the last record has a stop marker in place of an outgoing instruction, allowed even at a nonhalting state. The descriptor is a single letter followed by the register values in delimited unary blocks, each preceded by a fixed separator. Parsing stops at the first terminator. The remaining letters are irrelevant.

The trace follows direction 0. In a nondeterministic tree automaton each direction-1 successor off this spine enters an accepting idle sink without changing counts or making further reports. Under all-values B the common prefix shares the bound of the successful spine.

A finite scanner checks well-formedness, the initial zero configuration, agreement of each transition with the next control location, absence of outgoing instructions at halt, and correctness of each conditional branch by emptiness of the tested block. It can also require the final control to be an event. We call these tests \emph{syntax}. Because the descriptor precedes the lengths, the prescribed change $\delta\in\{-1,0,1\}$ for each register is known in advance. For adjacent lengths $x,y$ of that register the remaining test is
\begin{equation}\label{eq:adjust}
 X=x+\max(\delta,0),\qquad Y=y+\max(-\delta,0),\qquad X=Y .
\end{equation}
A scanner that selects an edge, register and orientation can collect $X,Y$ in either order on B and S, using the separators for the constant additions. It scans the intervening blocks with idle updates. The inequality checker then uses~\eqref{eq:padding}. A checked pair on a genuine edge $i\to i+1$ has $X=Y\le i+1$ since one register changes by at most one each step from zero.

\subsection{One comparison per play}

A universal choice of edge and register checks \emph{all} adjacent updates on the same input. Defender also chooses which of the two adjusted lengths goes on B, before either length is read. Runner may choose the padding separately in response to each request. Thus a single play needs only one comparison.

\begin{theorem}[Alternating stabilization]\label{thm:onealt}
For simultaneous thresholds the stabilization problem is $\Sigma^0_2$-complete for alternating automata with one B and one S, no resets and at most one report of each per play. The reduction always yields increasing languages with proper union.
\end{theorem}

\begin{proof}
The automaton imposes three obligations on the same leftmost branch.

\begin{enumerate}
\item The syntax scan requires an event in the final record.
\item The time scan increments B once per nonfinal descriptor and reports at the terminator.
\item A third scan keeps both counters idle. At each nonfinal descriptor Defender may continue scanning or select a register and one of the two weak orientations of~\eqref{eq:adjust}. A selection starts the comparison ending with~\eqref{eq:padding}. The continuing scan succeeds at the terminator.
\end{enumerate}

Initial and local conjunctions of occurrences implement these obligations. When a choice coincides with reading a descriptor its effect on the current letter belongs to that transition. The syntax and time scans must see their terminator. All nonterminal priorities are odd and the success sink is even, so the test is a reachability condition with the stated reports. Every selected comparison uses its own padding on the fixed input.

If any update is wrong, one orientation fails at every cap. If all pass, induction on the records identifies the displayed configurations with the unique computation. Conversely on an actual event prefix of length $m$, every comparison has least feasible cap at most $m$ by~\eqref{eq:padding} and~\eqref{eq:adjust}. Runner can therefore pad the selected comparison to any $n\ge m$, and the time obligation excludes all smaller $n$. Hence
\begin{equation}\label{eq:event}
  M_n=\{t:\text{the trace on }t\text{ is a genuine event prefix of length at most }n\}.
\end{equation}
For $m=0$ there is no comparison and the initial event condition suffices on a genuine trace. A malformed trace or a missing terminator never passes. By~\eqref{eq:event} the chain increases, and an event at time $m$ gives a nonempty cylinder first admitted at $m$, with regular witnesses obtained by constant padding. The chain therefore stabilizes exactly when there are finitely many events. Nontraces keep the union proper, and an independent always accepted initial tag can make it nonempty if desired. The fixed-level upper bound and the event reduction give completeness.
\end{proof}

Without alternation Runner can still exhibit a single incorrect update. This reverses the role of the displayed computation. A long \emph{correct} prefix will force a large payment because it offers no error to exhibit.

\begin{samepage}
\begin{theorem}[Nondeterministic universality]\label{thm:onepair}
Uniform universality for simultaneous thresholds is $\Sigma^0_1$-complete even for nondeterministic automata with one B and one S, no resets and at most one report per counter on a path. The family can be increasing with union all trees. With a fixed proper regular union, stabilization is already undecidable under these same resource restrictions.
\end{theorem}
\end{samepage}

\begin{proof}
We allow any final record and give Runner three alternatives.

\begin{itemize}
\item A syntax failure costs zero, including absence of a terminator, a regular condition on the infinite branch.
\item The time scan pays $m$ by counting nonfinal descriptors on B and reporting at the terminator.
\item An error scan guesses one edge, register and orientation before the blocks, and uses a \emph{strict} comparison in~\eqref{eq:padding} to witness a wrong update in~\eqref{eq:adjust}.
\end{itemize}

A deterministic syntax scanner runs in parallel with either of the last two alternatives. If the comparison finishes first, the scanner continues with idle counters. If the scanner finishes first, padding may continue. A finite regular control test requires both successes, so a comparison that is never selected or whose padding never ends loses. For a syntactically correct trace the least cap is exactly
\begin{equation}\label{eq:errors}
 \min\bigl(\{m\}\cup
    \{\min(X,Y):\text{some displayed comparison has }X\ne Y\}\bigr).
\end{equation}
The smaller adjusted count must be assigned to B to witness a mismatch. True equalities never pass a strict comparison. Thus the family increases and every input has finite cost.

If the program halts at time $h$, all traces of length at most $h$ cost at most $h$. A longer syntactically correct trace must have a first wrong edge $i\to i+1$ with $i<h$. Otherwise its correct prefix ends at halt with a further instruction, contradicting syntax. For a wrong register at this first error the source is genuine, so $X\le i+1\le h$, even if the next displayed length is enormous. Equation~\eqref{eq:errors} bounds the cost by $h$, attained by the genuine length-$h$ trace. When $h=0$ there is no syntactically correct longer trace. If the program runs forever, the genuine prefixes have costs exactly $m$ for all $m$. Hence a universal level exists precisely in the halting case.

To fix the limiting language to a proper nonempty regular language, require an initial tag and start the same construction one level later. The binary coding described after the one-exception construction below keeps the alphabet fixed across programs. With the tag represented by a single bit, the union is always the same root cylinder. Stabilization is then equivalent to the same halting test.
\end{proof}

\begin{samepage}
\subsection{Two thresholds with joint resets}\label{sec:onefront}

Does knowing the union help in the tagged reduction? One might try to compute it and test successive levels for equality with it. Even on a single branch, however, the union can compare two unary blocks by~\eqref{eq:padding}. We ask instead whether the complement of a candidate level contains \emph{any} tree accepted at some threshold.

For this purpose a run has two independent requirements, a budget $b$ for its B reports and a demand $d$ for its S reports. Once the feasible pairs are known, the shared-threshold question asks whether this set meets the line $d=b+1$.

\begin{fact}[Two thresholds with joint resets]
Let $A$ be nondeterministic with one B and one S counter and any number of non-destructive reports. Every reset, if present, clears both counters together at one point in the instruction list. Let $M_{b,d}^{*}$ consist of trees admitting a run with even parity on every branch, all B reports at most $b$ and all S reports at least $d$. For every given regular tree language $R$ the set
\[
 \{(b,d)\in\N^2:R\cap M_{b,d}^{*}\ne\varnothing\}
\]
is effectively definable in Presburger arithmetic. Consequently, on the promise that $(M_n)$ is increasing, stabilization for these automata is $\Sigma^0_1$-complete, even with at most one report per counter per play. No description of the union is needed.
\end{fact}
\end{samepage}

The proof has two parts. Between resets, increasing the budget by one induces a map on the demands attainable at the vertices of a finite game. Its iterates eventually repeat up to translation. At a joint reset the two numerical values disappear, so only the finite control and the largest priority seen since the preceding reset need to pass to the next game.

\subsubsection{The reset-free exit game}

In the absence of resets, the first S report on a branch suffices because later reports can only be larger or equal. For B, the issue is how long to keep counting on a branch that may never report again. The accounting bit of Section~\ref{sec:variants} lets us charge B increments as they occur. Once accounting stops, every subsequent B report loses. Stopping just before the first excess increment is safe on a successful run, since no later report could meet the budget.

An empty alphabet gives the empty set of pairs. Otherwise the first player announces a letter and positional offers for $R$ as in the regular witness game of Section~\ref{sec:stabilization}, together with a transition of $A$ at its current state. The opponent chooses a direction, which determines the successor of $A$ uniquely. A deterministic parity monitor combines the condition for $R$ on that branch with parity for $A$. Intermediate vertices separate the instructions and allow the announcing player to stop accounting just before an increment. A failed accounting check leads to a losing sink. The only remaining numerical operations are spending one unit of B budget, earning one S unit and testing S.

A direction history determines all the preceding choices under a fixed announcing strategy. The strategy thus unfolds to one tree and one run. Conversely an eligible tree and run supply such a strategy with the accounting rule above. This is where we use nondeterminism. Two obligations reached in the same direction could otherwise announce different letters at the next node.

For remaining budget $b$ let $U_b$ be the winning region when S is ignored. Starting at $q$ with S at zero, let $v_b(q)$ be the supremum of the integer demands that the announcing player can guarantee at the first S report, still meeting parity and the B budget. A branch without a report owes nothing. We allow negative demands, so $U_b=\{q:v_b(q)>-\infty\}$ since demand zero adds no constraint. Finite values are attained by discreteness. The value $+\infty$ means that every finite demand can be met, possibly by different strategies. At the initial vertex $q_0$ the desired test is $d\le v_b(q_0)$.

For example, at $q_0$ the player may report immediately and win, or spend two B units to earn one S unit and return to $q_0$. Waiting forever loses. Here $v_b(q_0)=\lfloor b/2\rfloor$. Spending changes the available budget, whereas earning changes only the residual demand. We use these two dependencies in that order.

The region $U_b$ is computed by an ordinary parity game in which a spend succeeds precisely for destinations in $U_{b-1}$, with $U_{-1}=\varnothing$. For the demand calculation within budget $b$ there are then two kinds of exits.
\begin{itemize}
\item A spend leading to $q$ pays $v_{b-1}(q)$, with $v_{-1}\equiv-\infty$.
\item A first S report followed by $q$ pays zero if $q\in U_b$ and $-\infty$ otherwise.
\end{itemize}
The payoff is the exit payment plus the S units earned so far. A play without an exit pays $+\infty$ or $-\infty$ according to parity. Indeed, after earning $u$ units before a spend, the remaining demand is $d-u$. A winning continuation witnesses this demand at the successor. Conversely a winning exit strategy can be continued separately at each exit history for its remaining demand. In particular a payment of $+\infty$ requires no strategy uniform in that demand.

\subsubsection{Which finite payments can occur?}

We now vary the finite exit payments $x_j$, allowing real payments and real demands. Let $W(y)$ be the set of vertices winning at demand $y$. An exit of type $j$ succeeds when $x_j\ge y$, and an earning edge to $q$ succeeds exactly when $q\in W(y-1)$. Infinite payments give the same verdict at every finite demand. With these edges treated as terminals the remaining test is a parity game.

At or below the smallest finite payment the set $W$ is constant, given by the parity game where every finite payment succeeds and earning edges continue normally. Above all finite payments the same update from $W(y-1)$ repeats. For integral payments this computes all integral thresholds. The sets decrease, so two consecutive equal sets above the payments give a fixed point. With no finite payments the game is purely qualitative.

\begin{fact}[Finite values of an exit game]
For a game with $h$ vertices, changing the finite payments by at most $a$ preserves the signs of infinite values and changes each finite value by at most $a$. Every finite value belongs to
\begin{equation}\label{eq:choices}
                 \{x_j+t:j\text{ a finite payment index},\ 0\le t<h,\ t\in\N\}.
\end{equation}
\end{fact}
\begin{proof}
A strategy meeting a given demand still meets it lowered by $a$ after the payments change. Applying this observation in both directions gives the first assertion, including the infinite cases.

Suppose a finite value $z$ were absent from~\eqref{eq:choices}. For some $0<\epsilon<1/2$ the interval $[z-\epsilon,z+\epsilon]$ misses that finite set. The winning sets at its endpoints differ, while their immediate exit tests agree. Hence the winning sets one unit lower must also differ. Repeating the argument at offsets $0,\ldots,h-1$ forces strict drops on the $h+1$ disjoint intervals with offsets $0,\ldots,h$. A nested family of subsets of $h$ vertices cannot have so many strict drops.
\end{proof}

The argument permits arbitrary waiting, including infinite plays that never earn a unit. The offset $h-1$ is attained on a chain of $h$ vertices with one unit earned per edge and a single finite exit from the last vertex.

\subsubsection{Eventual linear periodicity}

As $b$ increases, every feasible strategy remains feasible. Each coordinate of $v_b$ is therefore nondecreasing, so its status as $-\infty$, finite or $+\infty$ eventually stabilizes. We can recognize stabilization of the status vector. The preceding statuses determine $U_{b-1}$ and hence $U_b$, and varying the finite payments cannot change the next statuses by the exit-game lemma. Two identical successive status vectors therefore suffice.

From then on we retain the finite coordinates and adjoin a coordinate of value zero for the report payment. This last coordinate is copied. Treating even the report payment as a variable gives a fixed map $T$ on a real vector space with $x_{b+1}=T(x_b)$ along our orbit. By the lemma, $T$ is nonexpansive in the supremum norm and each output equals one of the forms in~\eqref{eq:choices}, including the copied coordinate. On any region where these forms have fixed weak order, each output follows a single form. Indeed the region is convex, and by continuity the output cannot switch between two distinct values without a tie.

\begin{fact}[A period with a translation]
There are computable integers $B\ge0$, $p>0$ and an integral vector $a$ such that $x_{b+p}=x_b+a$ for all $b\ge B$.
\end{fact}
\begin{proof}
We first show that a period must exist, specializing Kohlberg's invariant half-line theorem~\cite{Koh} by the discount argument of~\cite[author's text, proof of Theorem~3.2]{Gun}. For $0<\lambda<1$ the contraction $y\mapsto T(\lambda y)$ has a unique fixed point $y_\lambda$. Along some sequence of $\lambda$ tending to one, the same forms are selected, so
\[
             y_\lambda=\lambda P y_\lambda+c
\]
where $P$ has one unit entry per row and all other entries zero, and $c$ is integral. The solution of this linear system is rational in $\lambda$. Its pole at one is at most simple since $\|y_\lambda\|_\infty\le\|c\|_\infty/(1-\lambda)$. Thus along the sequence $y_\lambda=u\mu+w+o(1)$ for $u=(1-\lambda)^{-1}$ and rational vectors $\mu,w$.

On the ray $w+s\mu$ all pairwise comparisons of the forms eventually stabilize, so $T(w+s\mu)$ is eventually affine in $s$. At $s=u-1$ we have $\lambda y_\lambda=w+s\mu+o(1)$. By nonexpansiveness and the fixed point equation, $T(w+s\mu)$ differs from $w+(s+1)\mu$ by $o(1)$ along this unbounded sequence. The two affine functions must therefore agree for all sufficiently large $s$.

Starting far enough along the ray and iterating, nonexpansiveness bounds the distance of the orbit from this translated ray. Hence $x_b-b\mu$ stays bounded. It takes only finitely many values because $x_b$ is integral and $\mu$ rational. For each recurrent residual $r$, the function $T(b\mu+r)$ is eventually affine in $b$ with slope $\mu$ by boundedness along the recurring subsequence. Thus the next residual eventually depends only on $r$. The residuals become periodic, giving the asserted translation $a=p\mu$.

For effectivity we can dispense with the ray itself. Repeated differences alone would be insufficient evidence, since a growing payment may later cross a constant one. We enumerate pairs $(B,p)$ in order of increasing $B+p$, with $B$ in the stable regime and $p>0$. Computing the orbit up to $B+p$ gives a candidate $a=x_{B+p}-x_B$. For each $B\le i<B+p$ we check two conditions on $x_i+t a$ for $t\ge0$.
\begin{enumerate}
\item All forms in~\eqref{eq:choices} keep their weak order, including ties.
\item Every form giving output coordinate $j$ at $t=0$ has slope $a_j$.
\end{enumerate}
These are finite comparisons of intercepts and slopes. They give $T(x_i+t a)=x_{i+1}+t a$ on each ray, and induction through successive periods certifies the whole tail.

Why must a pair pass? For a period of the eventual residuals, the orbit in each residue class lies on one ray of direction $a=p\mu$. Beyond the finitely many last changes of order on these rays the first condition holds. Each selected form agrees at successive orbit points with the translated output, so its slope is exactly $a_j$. Tied forms have equal slopes there. Increasing $B$ beyond all those changes therefore makes both tests succeed.
\end{proof}

The example $v_b(q_0)=\lfloor b/2\rfloor$ illustrates both tests. With one vertex for each of the two spends, one for earning and one for the accepting continuation after reporting, the four values for $b\ge2$ are
\[
  \bigl(\lfloor b/2\rfloor,\ \lceil b/2\rceil,\
          1+\lfloor b/2\rfloor,\ 0\bigr),
\]
where the continuation reports immediately at every step. A translation by one budget unit cannot work since the first difference alternates. Two units give the translation $(1,1,1,0)$, with zero also on the copied coordinate. At $b=4$ the first value still ties the constant form $0+2$, and their slopes differ. At $b=10$ and $11$ all growing forms exceed every constant form, whose largest offset is three. The two rays then certify period two.

For an initial vertex with finite coordinate $j$ in the stable regime, the desired tail is the union over $B\le i<B+p$ of
\[
       \{(b,d)\in\N^2:\exists t\in\N\quad b=i+tp,\quad d\le (x_i)_j+t a_j\}.
\]
This is a Presburger description. A constant infinite status admits all demands or none, and the finitely many earlier budgets are handled individually.

\subsubsection{Composition at joint resets}

A joint reset erases both counts but leaves the priorities seen on the way to it relevant to parity. As in open parity games~\cite[Definitions~7--9]{Wat}, a segment will report its exit and maximum priority.

\begin{proof}[Proof of the two-threshold assertion]
We split the witness game at every joint reset, retaining the full finite control, including the monitor for $R$ and any unfinished instruction list. The accounting bit starts active in each new segment. An unreported B excess is harmless if a reset intervenes before the next report.

For a starting vertex $q$ with fresh counters and a set $X$ of pairs $(r,i)$, ask whether the announcing player can meet the report tests until the next reset and ensure that the vertex $r$ just after it and the maximum priority $i$ through that reset belong as a pair to $X$. A play never reaching a reset must satisfy all reports and parity. The test is effectively Presburger in $(b,d)$ by the reset-free game argument above. A finite register records the running maximum, without changing the priorities actually emitted, and at the first reset the play moves to a winning or losing sink according to $X$.

In a finite parity game at $q$ the announcing player chooses a set $X$ passing this test. The opponent selects $(r,i)\in X$ and play resumes at $r$ with priority $i$ on this move. A player with no choice loses. A winning strategy expands one segment at a time using the witnesses to the tests.

Conversely, given a winning strategy in the original game, at each boundary the announcing player offers the set of all exits possible under its continuation. Each selected exit can be realized by extending the simulated history by a finite segment. Every infinite sequence of such choices gives an original play since each completed segment contains at least the reset step. Taking the maxima of these finite segments preserves the largest recurring priority, while an infinite final segment is covered by its local test. Thus the games agree. There are only finitely many possible sets and starting vertices, so the winning region as a function of $(b,d)$ is given by a finite Boolean combination of the segment tests.

Finally $M_m=M^*_{m,m+1}$. For a candidate cutoff $N$, taking $R=\overline{M_N}$ lets us decide whether any feasible pair lies on $d=b+1$. Absence of such a pair means $M_N=\bigcup_m M_m$, precisely stabilization at $N$ under the increasingness promise. Searching for such an $N$ gives the $\Sigma^0_1$ upper bound, and Theorem~\ref{thm:onepair} gives hardness.
\end{proof}

\subsection{Stabilization without monotonicity}

Without the promise, one missing level per tree suffices to prevent a common cutoff. The missing level will be the length of the computation prefix displayed by the tree, provided that the prefix is genuine and ends at an event. Thus each individual tree eventually belongs to every level, while the last exception can occur arbitrarily late across trees.
\begin{samepage}
\begin{fact}[One exceptional level]
For arbitrary families, nondeterministic stabilization is already $\Sigma^0_2$-complete with one B and one S, no resets and at most one report of each per play. In fact every tree in the reduction belongs to all but at most one level.
\end{fact}
\end{samepage}
\begin{proof}
With the event syntax of Theorem~\ref{thm:onealt}, let $C_m$ be the set of trees encoding a genuine prefix of length $m$ ending at an event. As in Theorem~\ref{thm:onepair}, syntax failure, including a missing terminator or a non-event final state, suffices for acceptance. On correct syntax we retain the strict error alternative but replace the time alternative by a choice of two scans. One reports $m+1$ on B, with the extra increment at the terminator, and the other reports $m$ on S. The first succeeds for $m<n$ and the second for $m>n$.

When $m=n$, both time scans fail. For a false trace the source at the first bad edge $i\to i+1$ is genuine. A wrong register there has $\min(X,Y)\le X\le i+1\le n$, so the strict error alternative succeeds. A genuine trace has no such error. This includes $n=0$, when a well-formed zero-step trace has no update to test. We obtain
\[
                    M_n=T_\Sigma\mathbin{\backslash} C_n .
\]
The first terminator fixes the length, so the $C_n$ are pairwise disjoint. Each is nonempty exactly at an event time. Finitely many events give an eventually universal family, whereas infinitely many give arbitrarily late levels missing a tree present at every other level. Hardness follows from Section~\ref{sec:source} and membership from fixed-level equality.
\end{proof}

A fixed alphabet suffices for all these reductions. Equal-length binary blocks encode descriptors and punctuation, with updates on the last bit. The syntax test detects invalid codes up to the first valid terminator, after which padding uses whole blocks and ignores their contents. A fixed initial tag can remain a single bit.

\begin{observation}[A cardinality parameter of both signs]
Theorem~\ref{thm:onealt} has a counterpart in weak monadic second-order logic on the leftmost branch. For each universally chosen position, register and orientation, the syntax determines finite sets $U,V$ of increment positions before padding, including separate separators for constant additions. The existential choice of a finite set $P$ beyond the trace and a singleton $Z$ beyond both $P$ and the trace implements the weak comparison in~\eqref{eq:padding} by
\[
 |U\cup P|\le n \ \land\ \neg(|V\cup P\cup Z|\le n).
\]
All finite padding sizes are possible, including zero. The time test counts nonfinal descriptors. Finite sets of positions encode the states of each scan, and a finite chain of child-0 edges defines membership in the leftmost branch. Unions can be named by new set variables. For fixed $n$ the cardinality tests expand into ordinary formulas. Finiteness on binary trees means that the prefix closure has no infinite branch, so weak set quantifiers can be relativized in MSO. Rabin's theorem~\cite{Rabin} gives effective regularity of each level and hence the same $\Sigma^0_2$ classification for stabilization, even under semantic monotonicity.

The negative occurrence of the cardinality test is essential to this encoding. Positive cost MSO disallows it, and we assume no general translation of positive cost MSO to our automata. For related distinctions see Colcombet~\cite[Section~2.1]{Col13} on positivity and B\`es~\cite[Theorem~3.6]{Bes} on cardinality relations in ordered weak monadic logic.
\end{observation}

\subsection{Repeated comparisons with two pairs}

With one pair we used the input to display a computation and checked a single edge on each play. A second pair lets us transfer a number repeatedly. While one pair checks how many units were read, the other can already be preparing the next value. The input then needs to specify only which event to wait for.

\begin{samepage}
\begin{theorem}[Nondeterministic stabilization]\label{thm:twopair}
For increasing simultaneous chains, stabilization is $\Sigma^0_2$-complete even for nondeterministic automata with two B and two S counters using reachability and reading a single branch.
\end{theorem}
\end{samepage}

\begin{proof}
Each pair, $A$ or $C$, consists of a B and an S counter whose counts evolve identically up to an instruction called \emph{finish}. This instruction reports B, increments S once, reports S and resets both. A common count $z$ passes exactly when $z\le n<z+1$, or $z=n$. The continuation is fixed independently of the reports, and a failed report spoils the entire path.

Suppose $A$ holds $x$ and $C$ holds zero. Let $F(x)$ be the output length, when defined, of a deterministic unary-to-unary finite-state transducer on input of length $x$. It may reject and has bounded output per transition and at termination. Two finishes suffice to force the transducer to read exactly $x$ symbols without inspecting either pair.

\begin{enumerate}
\item The automaton guesses a finite $t$ by incrementing both pairs together $t$ times, then finishes $A$.
\item It guesses a finite $u$ by incrementing $C$ once per input symbol of a transducer run. Each output symbol increments $A$ once, on a separate step if necessary. At an accepting transducer end state the automaton finishes $C$.
\end{enumerate}

The two finishes require $x+t=n=t+u$. Hence $u=x$, and the pairs now hold $F(x),0$. Conversely, for a defined transduction with $x,F(x)\le n$, the choices $t=n-x$ and $u=x$ implement the step with every intermediate B count within the cap. With check-only B, processing the last output once more will also enforce its bound. All guesses use fresh positions of the infinite suffix. Only arrival in a success sink wins, so no infinite unfinished computation qualifies.

For an event program $P$ from Section~\ref{sec:source}, a deterministic register program starts with $j$ in its first register and zeros elsewhere. It keeps the request in a separate register, simulates $P$ from zero until its $(j+1)$-st event, clears every register and accepts. If the requested event never occurs, it never accepts.

The numerical code of a register vector $\mathbf r$ is $x=\prod_i p_i^{r_i}$ for distinct primes with $p_1=2$. An increment of register $i$ multiplies $x$ by $p_i$. A nonzero branch divides by $p_i$ with zero remainder, and a zero branch copies the input with nonzero remainder. Each operation is a unary finite-state transduction. Both branches may be offered because the finite residue test enforces the correct one while reading the stream of unit actions. The hidden counts remain unavailable to the control.

On the leftmost branch, the automaton reads $a^\ell b$ with $\ell>0$, filling $A$ to $\ell$. Finite control rejects divisibility of $\ell$ by any $p_i$ with $i>1$. The automaton ignores subsequent input letters and simulates each instruction by a transfer. After clearing, a final transfer is defined only on the one-letter word, with empty output, and leads to success.

The initial divisibility check still allows $\ell=2^j d$ with $d$ coprime to all coding primes. Each transfer simulating a program instruction preserves this factor $d$, which changes none of the branch tests. Once all registers are zero, the code is exactly $d$. The final singleton test thus forces $d=1$ and excludes every spurious length.

An accepting path thus exists precisely when $\ell=2^j$, the requested event occurs, and $n$ bounds the initial length and every code on the resulting finite computation. A larger cap merely changes the padding lengths, so the levels increase and their union is proper. With finitely many events only finitely many input lengths qualify, each with a finite required maximum independent of the continuation. With infinitely many events the lengths $2^j$ themselves give unbounded lower bounds. By Section~\ref{sec:source} this yields the required hardness, and fixed-level equality gives membership.
\end{proof}

\begin{observation}[Nonstrict lower thresholds]
The classifications are unchanged if S reports must be $\ge n$. In Section~\ref{sec:onefront} the line becomes $(m,m)$. The weak comparison uses $x+k\le n\le y+k$ and the strict one adds an increment to B, giving $x+1+k\le n\le y+k$. The weak comparison keeps its least cap. The strict comparison has least cap $x+1$ when $x<y$, so in~\eqref{eq:errors} each error alternative costs one more. The halting bound $h+1$ still suffices and genuine traces still cost $m$.

Without monotonicity the two time alternatives test $m+2\le n$ on B or $m\ge n$ on S. The sole excluded level for a genuine event prefix is now $m+1$, and every first error costs at most $m+1$. In the transfer construction both members of a pair report without the extra increment, so $z\le n\le z$ enforces the same equation.
\end{observation}

\subsection{The remaining case of independent resets}

What is the exact complexity of stabilization for a nondeterministic automaton with one pair, independent resets and a promise of increasingness, when no union is supplied? Theorem~\ref{thm:onepair} gives undecidability and the fixed-level test gives a $\Sigma^0_2$ upper bound. If a regular union is given and promised correct, the problem is $\Sigma^0_1$-complete by the tagged reduction and the test for attaining the union.

The difficulty without that information lies at the boundary of two segments. With joint resets, each B unit can be spent only once within a segment and the first S report suffices. Resetting B alone can leave an arbitrarily large S value for the next segment. Even one S increment followed by a B reset permits an S report at demand one, which a joint reset would preclude. Thus a description by the exit and maximum priority alone loses information that the next segment may need.

\appendix
\section{Game and word-automaton facts}\label{app:games}

We give the ingredients of determinacy and finite control used above, in the form of the attractor argument for parity games~\cite{Zielonka} and the ordered-tree construction for B\"uchi determinization~\cite{Safra}.

\subsection{Positional strategies}

A total finitely branching parity arena with finitely many priorities can be put in vertex form by subdividing edges to carry their priorities. The remaining vertices have priority zero and terminals become sinks of the prescribed parity. The attractor $\operatorname{Attr}_i(S)$ starts with $S$. Each successor stage adds the $i$-vertices with some successor in the preceding set and the opponent vertices with every successor there. Limit stages take unions. The construction stabilizes since the arena is a set. From $\operatorname{Attr}_i(S)\setminus S$, player $i$ forces a visit to $S$ in finitely many moves, since a positional choice at an $i$-vertex and every move at an opponent vertex decrease the first-entry ordinal. Outside the attractor all moves of $i$ stay outside and the opponent can choose to stay outside.

We induct on the number of priorities, with the empty arena as base. Let $p$ be highest, $i=p\bmod 2$ with player zero favouring even, and $j=1-i$. In the current residual arena the complement of the $i$-attractor to priority $p$ is solvable by induction. Whenever $j$ wins anywhere in that complement we remove the $j$-attractor of this winning region in the current arena and repeat. At a limit we intersect the residuals. Every remaining $j$-vertex retains all its original successors, and at an $i$-vertex the decreasing nonempty subsets of its finite successor set have nonempty intersection. Thus the residual stays total and the process stops since every proper removal deletes a vertex.

On a removed layer the $j$-attractor strategy leads to its target, where the inductive strategy takes over. Within the residual, $i$ cannot leave the complement of the $i$-attractor or move there from a $j$-winning to an $i$-winning vertex. A move out of the residual reaches an earlier removed layer. Since these moves strictly decrease the removal ordinal they occur only finitely often. The positional choices therefore win on every removed layer.

On the terminal residual $i$ wins everywhere. The strategy attracts to priority $p$, chooses any residual successor there on $i$'s turn and follows the inductive strategy outside the attractor. Either $p$ occurs infinitely often or a suffix stays in the inductively winning part. Together these strategies prove simultaneous positional determinacy. On a finite arena all iterations are finite and give an algorithm.

\subsection{Positionality for the Rabin player}

On a finite graph with events on edges, the Rabin player wants some pair with finitely many bad and infinitely many good events. The one-sided positionality used in Section~\ref{sec:correction} rests on closure of losing streams under interleaving. If two infinite losing streams are interleaved preserving their internal orders, any infinitely recurring good event occurs infinitely often in at least one stream. That stream also supplies infinitely many corresponding bad events. Determinacy follows from the finite permutation construction below.

We induct on the size of the graph including edges. If the Rabin player has no choices the result is immediate. Otherwise we split the choices at one of that player's vertices $x$ into two nonempty parts. A nonempty winning region in either smaller game remains winning with its positional strategy in the original game. Induction applies to the smaller complement of its attractor. The opponent can stay outside, and entering the attractor gives the Rabin player a win, so the positional choices combine.

If the Rabin player loses everywhere in both restricted games, the opponent follows either winning strategy until the first visit to $x$, winning if there is no such visit. From $x$ the opponent keeps two independent winning strategies starting there. The first edge of each excursion selects the history to resume at $x$. An excursion that never returns has a losing tail for the Rabin player. If only one projection is infinite the same holds after the last excursion of the other type. Two infinite projections give a losing interleaving. In all cases finite prefixes are irrelevant, independently of the number of pairs.

\subsection{Deterministic tests on words}

A nondeterministic parity word automaton converts to a B\"uchi automaton by guessing an even priority and a cut after which no greater priority is allowed, and requiring the guessed priority infinitely often. Transition acceptance can be stored in a bit of the successor state. Let a B\"uchi automaton have $s$ states and accepting set $F$.

A determinized state is a finite ordered rooted tree labelled by nonempty sets of states. Siblings are disjoint, each child is a subset of its parent, and the union of the children is a proper subset of the parent. Nodes have distinct names from $\{1,\ldots,2s\}$. Initially the root holds the initial states, with the empty tree a rejecting sink. Each letter induces the following update, with a fixed traversal and the least available names.
\begin{enumerate}
\item Each old label becomes its successor set. Each old node gains a youngest child labelled by the accepting part of the updated label.
\item From the root down, a state present in an older sibling disappears from younger siblings and their descendants. Empty nodes disappear with their subtrees.
\item When the children cover a surviving node's label, the node turns green for this step and loses all descendants. This proceeds from the root down so only surviving marks count. All deleted names are recorded and remain unavailable throughout the update.
\end{enumerate}
Each surviving node now has a state absent from its children, and these private states are distinct. At most $s$ nodes survive, so $2s$ names suffice even during creation. Acceptance requires some name that is eventually never deleted and is green infinitely often.

For soundness, consider the permanent node of such a name after its final creation. If the node turns green at consecutive green times $i<j$, every state in its label at $j$ can be reached from some state in its label at $i$ along the intervening input, visiting $F$ at a time in $(i,j]$. Indeed, just before the clearing at $j$, the state belonged to a child created after $i$. Tracing backwards within the child leads to an accepting state at its creation and then back through the parent. Pruning only removes possibilities. Since all label states are reachable from the initial set, consecutive green intervals yield arbitrarily long finite runs meeting $F$ in each completed interval. Finite branching gives an infinite branch of their prefix tree, hence an accepting run.

Conversely, the root label contains each successive state of an accepting run. Suppose a permanent node containing the run from some time on turns green only finitely often. After its last clearing, the next accepting visit places the state in one of its children, perhaps an older one after duplicate removal. Thereafter the run stays in a child and can change children only to an older sibling. New siblings appear on the right, so the number of older siblings never increases and strictly decreases at each change. Thus one permanent child eventually contains the run. Iterating without encountering a permanent infinitely green node contradicts the depth bound $s$.

\subsection{Boolean operations and finite memory}

A finite product of deterministic tests can store all event bits in its state. A Boolean combination of infinite-occurrence conditions is a Muller condition, depending only on the set of states recurring infinitely often. A maximum-parity monitor maintains a permutation of the states with the most recently seen first, starting in any order. A visit to the state in position $j$, numbered from 1, emits $2j$ if the set of the first $j$ states is accepting and $2j-1$ otherwise. The visited state then moves to the front.

If $r$ states recur, eventually the first $r$ are exactly those states and no larger position is visited. Position $r$ is used infinitely often, since otherwise the least recently seen recurring state would stay there forever without a visit. The largest recurring priority has precisely the required parity. In particular complements and finite Boolean combinations are effective. The product with a finite arena now gives finite-memory winning strategies by the positional result above.

\subsection{Finite descriptions for the reductions}\label{app:codes}

A table entry, indexed by letter, state, offer and named reply, specifies a direction, successor state, priority and finite instruction list. Numbering these finite sets and repeating available offers and replies after totalization gives common index ranges. In a nondeterministic table the two replies are named by direction. Fixed defaults handle missing or invalid data. With primitive-recursive list coding, saturation and the fixed-level tests use only bounded products, subsets, permutations and searches on explicit finite graphs. They are therefore primitive recursive in the table and caps. Reachability with one flag per coordinate detects a second report, even within a single instruction list. For one-branch reachability the idle sink and transitions can be checked syntactically.

Each source predicate fixes a testing program. A chain of $e$ increments of an initially zero register supplies the input index $e$. Bounded loops enumerate these initialization states, the fixed instructions and the resulting descriptors, control products and scanner transitions. In the two-pair construction the program fixes the register count and coding primes. Table generation is thus primitive recursive in $e$. Only the simulated computation performs the unbounded search.

\section{Scope of verification}\label{app:checks}

The finite tests and the formal proofs address different questions. The former compare concrete implementations on small instances. The latter establish the numbered results for the models and bounds specified below.

\subsection{Finite checks}

The companion script \texttt{verify.py} exercises finite instances of the constructions. A regular tree is presented by a finite graph with a label and two successors at each vertex. At a fixed cap the product with states and counts is an exact finite game for its unfolding, since histories retain directions even when successors coincide. The script checks positional strategies by looking for a reachable cycle with adverse maximum priority. It also compares a parity solver with exhaustive positional play on small arenas.

The projection tests propagate separate maxima of original counts at each permutation and level vector. These maxima need not occur together. Separate propagation is exact because availability depends only on the simulated vector and each original update commutes with maxima. A second enumeration stores both vectors. Other checks cover the one-unit shift, compulsory and optional increments, and the routing inequalities at changes of region. The routing checks assume the component guarantees. On finite presentations the script compares budgets for distinguished resets with a direct capped solution. In particular a priority-2 inner reset followed by an idle step and a priority-1 outer reset detects a monitor that forgets the interior maximum.

The script tests sharpening and repeated cut colours in small matrix monoids. On finite round sequences it deletes clearing edges and looks for cycles containing arrivals, then checks disjointness of the configuration sets in the interval argument. It compares cap tests and qualitative cycle tests on trace graphs, replays delayed routes in public-history games and solves again at the extracted caps. For regular presentations it compares the envelope with capped play and compares two searches for a failed inclusion. It also checks the accounting translations against direct saturation. The ordered-history checks compare a deterministic tree test on ultimately periodic words with direct reachability of an accepting cycle. They check the tick before an offer and compare the event monitor with the direct recurrence condition in~\eqref{eq:trace} on ultimately periodic inputs with two counters and both public parities.

The script compares finite-control scans for~\eqref{eq:event} and~\eqref{eq:errors} with arithmetic on genuine and erroneous traces. It also exercises the padding equivalence, unary transfers and the prime encoding. For Section~\ref{sec:onefront} it compares budget slices with explicitly expanded games on small arenas and checks the extrapolation test on examples. For joint resets it compares the game on exit sets with direct saturation of both counters. These checks concern the individual constructions. They do not establish the infinite-tree results, the arithmetical classifications or the size bounds.

\subsection{Formalized results and analytic refinements}

The \href{https://doi.org/10.5281/zenodo.25757614}{Lean~4 archive} records kernel verification of the twenty numbered results for the \href{https://doi.org/10.5281/zenodo.25757614/files/main.tex}{archived manuscript}, in the totalized model with the original bounds. For ordered reports the formal proofs transfer boundedness by uniform cost comparisons and use separate exact level tests for minimization. The direct translations in Section~\ref{sec:variants} preserve each level. For Theorems~\ref{thm:onealt}--\ref{thm:twopair} the formalization uses numerical codes for finite transition tables, an alternative trace encoding, bounded graph searches and \texttt{Classical.choice} for fixed finite enumerations. For each fixed source predicate the map on indices is primitive recursive.

The sharper width estimate, the $2c$ realization bound, the refined cut count, the quadratic estimate within a stable class and the linear dependence on strategy size are analytic refinements of the numbered statements. The growth bounds, time analysis, two-threshold Presburger description and its promise classification, and the one-exception construction also lie outside the archived proofs. The archive certifies neither general code extraction nor the finite tests.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}

\bibitem{BTCV}
M.~Benedikt, B.~ten Cate, T.~Colcombet and M.~Vanden Boom.
\doi{10.1109/LICS.2015.36}{The complexity of boundedness for guarded logics}.
In \emph{LICS 2015}, pp.~293--304. IEEE Computer Society, 2015.
\href{https://www.cs.ox.ac.uk/people/michael.vandenboom/papers/LICS15-gnfpb-long.pdf}{Extended text}.

\bibitem{Bes}
A.~B\`es.
\doi{10.2168/LMCS-9(4:18)2013}{Expansions of MSO by cardinality relations}.
\emph{Logical Methods in Computer Science} \textbf{9}(4), article~18, pp.~1--17, 2013.

\bibitem{BCKPV}
A.~Blumensath, T.~Colcombet, D.~Kuperberg, P.~Parys and M.~Vanden Boom.
\doi{10.1145/2603088.2603104}{Two-way cost automata and cost logics over infinite trees}.
In \emph{CSL--LICS 2014}, article~16, pp.~1--9. ACM, 2014.
\href{https://perso.ens-lyon.fr/denis.kuperberg/papers/CSLLICS14.pdf}{Extended text with Appendix~I.F}.

\bibitem{BOW}
A.~Blumensath, M.~Otto and M.~Weyer.
\doi{10.2168/LMCS-10(3:2)2014}{Decidability results for the boundedness problem}.
\emph{Logical Methods in Computer Science} \textbf{10}(3), article~2, pp.~1--43, 2014.

\bibitem{BC}
M.~Boja\'nczyk and T.~Colcombet.
\doi{10.23638/LMCS-13(4:3)2017}{Boundedness in languages of infinite words}.
\emph{Logical Methods in Computer Science} \textbf{13}(4), article~3, pp.~1--54, 2017.

\bibitem{Col09}
T.~Colcombet.
\doi{10.1007/978-3-642-02930-1_12}{The theory of stabilisation monoids and regular cost functions}.
In \emph{ICALP 2009}, Part II, LNCS 5556, pp.~139--150. Springer, 2009.

\bibitem{Col12}
T.~Colcombet.
\doi{10.4230/LIPIcs.STACS.2012.1}{Forms of determinism for automata (invited talk)}.
In \emph{STACS 2012}, LIPIcs 14, pp.~1--23. Schloss Dagstuhl, 2012.

\bibitem{HDR}
T.~Colcombet.
\href{https://www.irif.fr/~colcombe/Publications/habilitation-colcombet_v1.1.pdf}{\emph{Fonctions r\'eguli\`eres de co\^ut}}.
Habilitation \`a diriger des recherches (HDR), Universit\'e Paris Diderot -- Paris~7, 2013.
See especially Section~7.9, Proposition~7.42, pp.~141--145.

\bibitem{Col13}
T.~Colcombet.
\doi{10.2168/LMCS-9(3:3)2013}{Regular cost functions, Part I: Logic and algebra over words}.
\emph{Logical Methods in Computer Science} \textbf{9}(3), article~3, pp.~1--47, 2013.

\bibitem{FFT}
T.~Colcombet.
\doi{10.4171/Automata-1/18}{The factorisation forest theorem}.
In J.-\'E.~Pin (ed.), \emph{Handbook of Automata Theory}, vol.~1, pp.~653--693. EMS Press, 2021.
\href{https://www.irif.fr/~colcombe/Publications/handbook-fft-colcombet_non-final.pdf}{Author's text}.

\bibitem{CD}
T.~Colcombet and L.~Daviaud.
\doi{10.1007/s00224-015-9643-3}{Approximate comparison of functions computed by distance automata}.
\emph{Theory of Computing Systems} \textbf{58}(4), 579--613, 2016.

\bibitem{CKLV}
T.~Colcombet, D.~Kuperberg, C.~L\"oding and M.~Vanden Boom.
\doi{10.4230/LIPIcs.CSL.2013.215}{Deciding the weak definability of B\"uchi definable tree languages}.
In \emph{CSL 2013}, LIPIcs 23, pp.~215--230. Schloss Dagstuhl, 2013.

\bibitem{CL08}
T.~Colcombet and C.~L\"oding.
\doi{10.1007/978-3-540-70583-3_33}{The non-deterministic Mostowski hierarchy and distance-parity automata}.
In \emph{ICALP 2008}, Part II, LNCS 5126, pp.~398--409. Springer, 2008.

\bibitem{CLCSL}
T.~Colcombet and C.~L\"oding.
\doi{10.1007/978-3-540-87531-4_30}{The nesting-depth of disjunctive $\mu$-calculus for tree languages and the limitedness problem}.
In \emph{CSL 2008}, LNCS 5213, pp.~416--430. Springer, 2008.

\bibitem{CL10}
T.~Colcombet and C.~L\"oding.
\doi{10.1109/LICS.2010.36}{Regular cost functions over finite trees}.
In \emph{LICS 2010}, pp.~70--79. IEEE Computer Society, 2010.

\bibitem{FHKS}
N.~Fijalkow, F.~Horn, D.~Kuperberg and M.~Skrzypczak.
\doi{10.1007/978-3-662-47666-6_16}{Trading bounds for memory in games with counters}.
In \emph{ICALP 2015}, Part II, LNCS 9135, pp.~197--208. Springer, 2015.

\bibitem{Gun}
J.~Gunawardena.
\doi{10.1016/S0304-3975(02)00235-9}{From max-plus algebra to nonexpansive mappings: a nonlinear theory for discrete event systems}.
\emph{Theoretical Computer Science} \textbf{293}(1), 141--167, 2003.
\href{https://www.jeremy-gunawardena.com/papers/fmpatnm.pdf}{Author's text}.

\bibitem{IL}
O.~Idir and K.~Lehtinen.
\doi{10.4230/LIPIcs.ICALP.2025.160}{Using games and universal trees to characterise the nondeterministic index of tree languages}.
In \emph{ICALP 2025}, LIPIcs 334, pp.~160:1--160:19. Schloss Dagstuhl, 2025.

\bibitem{Koh}
E.~Kohlberg.
\doi{10.1287/moor.5.3.366}{Invariant half-lines of nonexpansive piecewise-linear transformations}.
\emph{Mathematics of Operations Research} \textbf{5}(3), 366--372, 1980.

\bibitem{KV}
D.~Kuperberg and M.~Vanden Boom.
\doi{10.4230/LIPIcs.FSTTCS.2011.66}{Quasi-weak cost automata: A new variant of weakness}.
In \emph{FSTTCS 2011}, LIPIcs 13, pp.~66--77. Schloss Dagstuhl, 2011.

\bibitem{Slides}
C.~L\"oding.
\href{https://regular-cost-functions.labri.fr/Loeding.pdf}{\emph{Regular Cost Functions on Infinite Trees}}.
TCRF workshop at Highlights, Berlin, 2018, slides~11--15.

\bibitem{PW}
Q.~Peng and P.~Wu.
\emph{Uniform Decidability of the Nondeterministic Rabin--Mostowski Parity Index Problem for Regular Languages of Infinite Trees}.
Preprint, December 29, 2026.
\doi{10.5281/zenodo.25776852}{doi:10.5281/zenodo.25776852}.
\href{https://github.com/zxcipo753/uniform-decidability-nondeterministic-rabin-mostowski-parity-index}{Companion repository}.

\bibitem{Rabin}
M.~O. Rabin.
\doi{10.1090/S0002-9947-1969-0246760-1}{Decidability of second-order theories and automata on infinite trees}.
\emph{Transactions of the American Mathematical Society} \textbf{141}, 1--35, 1969.

\bibitem{Safra}
S.~Safra.
\doi{10.1109/SFCS.1988.21948}{On the complexity of $\omega$-automata}.
In \emph{FOCS 1988}, pp.~319--327. IEEE Computer Society, 1988.

\bibitem{Schewe}
S.~Schewe.
\doi{10.1007/978-3-642-00596-1_13}{Tighter bounds for the determinisation of B\"uchi automata}.
In \emph{FoSSaCS 2009}, LNCS 5504, pp.~167--181. Springer, 2009.

\bibitem{VB11}
M.~Vanden Boom.
\doi{10.1007/978-3-642-22993-0_52}{Weak cost monadic logic over infinite trees}.
In \emph{MFCS 2011}, LNCS 6907, pp.~580--591. Springer, 2011.

\bibitem{VB12}
M.~T. Vanden Boom.
\href{https://www.cs.ox.ac.uk/people/michael.vandenboom/papers/thesis.pdf}{\emph{Weak Cost Automata over Infinite Trees}}.
D.Phil. thesis, University of Oxford, 2012.

\bibitem{Wat}
K.~Watanabe.
\doi{10.4230/LIPIcs.CALCO.2025.14}{Pareto fronts for compositionally solving string diagrams of parity games}.
In \emph{CALCO 2025}, LIPIcs 342, 14:1--14:20. Schloss Dagstuhl, 2025.

\bibitem{Zielonka}
W.~Zielonka.
\doi{10.1016/S0304-3975(98)00009-7}{Infinite games on finitely coloured graphs with applications to automata on infinite trees}.
\emph{Theoretical Computer Science} \textbf{200}(1--2), 135--183, 1998.

\end{thebibliography}
\endgroup
\end{document}